\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array,longtable,booktabs}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{173652}
\definecolor{refblue}{HTML}{14537C}
\definecolor{hairline}{HTML}{B5C5D0}
\usepackage[all]{nowidow}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Divergence of the capacity expansion for the binary deletion channel},
  pdfauthor={HONGREN CHEN},
  pdfsubject={Information theory. Small-deletion asymptotics. CC BY 4.0.},
  pdfkeywords={binary deletion channel, channel capacity, divergent series, saddle point, Lean 4},
  pdflang={en},pdfdisplaydoctitle=true,bookmarksnumbered=true}
\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem*{theorem*}{Theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\E}{\mathbb{E}}                       
\newcommand{\Efair}{\mathbb{E}_{\mathrm{fair}}}   
\newcommand{\R}{\mathbb{R}}
\newcommand{\Ranstarexp}{\mathbb{R}_{\mathrm{an}{*},\,\mathrm{exp}}}
\newcommand{\Ranstar}{\mathbb{R}_{\mathrm{an}{*}}}
\newcommand{\Ranexp}{\mathbb{R}_{\mathrm{an},\,\mathrm{exp}}}
\newcommand{\cD}{\mathcal{D}}                     
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\arXiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title{Divergence of the capacity expansion\\[3pt]for the binary deletion channel}
\author{HONGREN CHEN}
\date{2 January 2027}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
  {\color{ink}\LARGE\bfseries \@title\par}
  \vspace{9pt}
  {\large\@author\par}
  \vspace{1pt}
  independent researcher \quad \href{mailto:hungjenchen@telswarm.com}{\texttt{hungjenchen@telswarm.com}}\par
  {\small\href{https://orcid.org/0009-0002-2439-1432}{ORCID 0009-0002-2439-1432}\par}
  \vspace{3pt}
  {\small First draft 27 December 2026 \enspace\textperiodcentered\enspace Revised \@date\par}
  \end{center}
  {\color{hairline}\hrule}\vspace{4pt}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
Can the small-deletion expansion of the binary deletion channel capacity converge?
Write $C(p)$ for capacity in bits per input bit at retention probability $p$, and $h_2$ for binary entropy.
We prove that $C(1-d)+h_2(d)$ has a unique asymptotic expansion $\sum_{j\ge0}a_jd^j$
to every finite order as $d\downarrow0$, with
\[
  \lim_{j\to\infty}\frac{\ln j}{j}\max\bigl\{\abs{a_j},\abs{a_{j+1}}\bigr\}^{1/j}=\frac{1}{e\ln 2}.
\]
The series therefore has radius zero. This answers both parts of a question of Kanoria and Montanari.
We isolate the change in a finite transfer matrix pressure when one more run length is admitted.
Uniform complex estimates make it possible to extract coefficients from this difference.
Two conjugate saddle points determine the oscillation of $a_j$ and give an asymptotic equivalent
for $a_j^2-a_{j-1}a_{j+1}$. The formal series and its Euler derivatives satisfy no nontrivial local
analytic identity. We also prove an obstruction for finite formulas. Every function definable with
real parameters in the real field with restricted convergent generalized power series and global
exponentiation differs from capacity near $d=0$ by at least a power of $d$, with a fixed sign.
This applies to fixed finite-dimensional optimization problems with definable data.
\end{abstract}

{\small

\par}

\vfill
{\small
\newcommand{\contentsrow}[3]{\hyperref[#1]{#2\quad #3}\nobreak\dotfill\nobreak\pageref{#1}\par}
\newcommand{\contentsend}[2]{\hyperref[#1]{#2}\nobreak\dotfill\nobreak\pageref{#1}\par}
\setlength{\parskip}{1.2pt}
\noindent\begin{minipage}[t]{0.464\linewidth}
\contentsrow{sec:1}{1}{Introduction and results}
\contentsrow{sec:2}{2}{Channel and interactions}
\contentsrow{sec:3}{3}{A feasible transfer matrix}
\contentsrow{sec:4}{4}{Separating a long run}
\contentsrow{sec:5}{5}{Cutoffs and analytic pressure}
\contentsrow{sec:6}{6}{Pressure increments}
\end{minipage}\hfill
\begin{minipage}[t]{0.464\linewidth}
\contentsrow{sec:7}{7}{Saddles and coefficients}
\contentsrow{sec:8}{8}{Differential transcendence}
\contentsrow{sec:9}{9}{Finite formulas}
\contentsend{sec:formalization}{Formalization}
\contentsend{sec:methodology}{Contributions and review}
\contentsend{sec:references}{References}
\end{minipage}\par}
\vfill
{\color{hairline}\hrule}
\medskip
{\small
\textbf{Status and use.} This preprint is shared so that others working on the binary deletion channel
can use and scrutinize the results. AI systems produced the proof and most of the text under the
author's direction. The author has personally checked every formalized proposition in this paper against
its natural-language statement. The author has not yet read all the proofs in full. Multiple kernels
have checked a joint Lean~4 proof of all three main theorems. See the \hyperref[sec:formalization]{formalization}
and the \hyperref[sec:methodology]{author's~statement} for details.

\textcopyright{} 2027 HONGREN CHEN. This manuscript is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.
\par}
\clearpage

\section{Introduction}\label{sec:1}

\subsection{The channel and the question}\label{sec:1.1}

The binary deletion channel models the loss of synchronization when some symbols disappear
in transit~\cite{Mit09,CR21}.
The channel acts on a binary word by independently retaining each symbol with probability $p=1-d$,
in order. The receiver sees the resulting word and no position labels.
Thus the output is a random subsequence of the input, called a \emph{trace}, and the receiver is not told which
positions were deleted. We write $C(p)$ for the capacity of this channel, in bits per input bit, at retention
probability $p$. The number $d=1-p$ is the deletion probability, and $d=0$ is the noiseless endpoint.

Since the receiver cannot identify the missing positions, the usual formula for a discrete memoryless
channel does not apply. Dobrushin's coding theorem~\cite{Dob67} (see also
\cite[Theorem~3, arXiv version]{CR21}) identifies capacity with the limiting maximum mutual
information per input bit between an $n$-bit word and its trace. We give a quantitative version
in~\eqref{eq:2.1}. For lower bounds see~\cite{DG06,DM06,DM07,KD10}, including the Markov-input
bound of Diggavi and Grossglauser reproduced in~\cite[eq.~(9), arXiv version]{CR21}.
Upper bounds appear in~\cite{RD15,Che19}, two-sided bounds in~\cite{FD10,RC23}, and a bound
in the high-deletion regime in~\cite{Dal11}. Papailiopoulos~\cite{Pap26} gives a computer-assisted
approximation uniform in $d$.

At small deletion probabilities, Kalai, Mitzenmacher and Sudan~\cite{KMS10} obtained
asymptotically tight bounds by a counting argument. Kanoria and Montanari~\cite{KM10,KM13}
identified the linear and then the quadratic terms after the leading logarithmic correction.
See also~\cite[Theorem~4]{DSV12}, \cite{ISW16} and \cite[Section~5.1, arXiv version]{CR21}.
Related small-noise estimates have been studied for insertion channels~\cite{TD26} and
duplication channels~\cite{RA13}. We restate the result of~\cite{KM13} using the retention
parameter for capacity. In the following statement $\log$ denotes the base-$2$ logarithm.

\begin{theorem*}[Kanoria and Montanari {\cite[Theorem~I.1]{KM13}}]
For small $d$ and any $\varepsilon>0$,
\[
  C(1-d)=1+d\log d-A_1d+A_2d^2+O(d^{3-\varepsilon}),
\]
where
\[
  A_1=\log(2e)-\sum_{l=1}^{\infty}2^{-l-1}\,l\log l\approx 1.15416377
\]
and $A_2\approx 1.67814594$ is an explicit constant, defined in \cite[Theorem~I.1]{KM13} through convergent series.
A stationary binary source alternating between runs of zeros and ones with independent lengths
of law $p_L(l)=2^{-l}\bigl(1+d(l\ln l-c_2l/2)\bigr)$, where
$c_2=\sum_{l=1}^{\infty}2^{-l}\,l\ln l\approx 1.78628364$, attains capacity up to an error $O(d^{3-\varepsilon})$.
\end{theorem*}

In \href{https://ykanoria.github.io/Deletion_paper.pdf\#page=23}{Section~VI, question~1}
of~\cite[p.~6214]{KM13}, Kanoria and Montanari ask whether one can continue the expansion
\[
  C=1-d\log(1/d)-A_1d+\sum_{i=2}^{\infty}A_id^i
\]
to arbitrary finite order and whether the resulting power series has positive radius of convergence.
They expected affirmative answers to both questions. Their heuristic used exponential decay of
correlations in an optimal input. The first expectation holds. The second fails.

\textbf{The quantity studied here.}
Put $\lambda=\ln 2$ and let $h_2$ denote
binary entropy in bits. We use natural logarithms and entropies in nats except where bits are specified.
Write
\[
  H(d)=C(1-d)+h_2(d),\qquad q=d/(1-d),\qquad p=1/(1+q).
\]
The normalization used here absorbs an analytic term in addition to the logarithm in~\cite{KM13}.
Indeed,
$h_2(d)-d\log_2(1/d)=-(1-d)\log_2(1-d)$, so that
\[
  H(d)=\bigl[C(1-d)+d\log_2(1/d)\bigr]-(1-d)\log_2(1-d),
\]
where the final term on the right is analytic for $\abs{d}<1$. Adding it preserves the existence
of expansions to all finite orders and preserves the distinction between zero and positive
radius of convergence. Thus Theorem~\ref{thm:1}, in particular~\eqref{eq:2}, answers the question
in the original normalization as well.

\subsection{Main results}\label{sec:1.2}

Throughout, $H$, $q$, $\lambda$ and $h_2$ are as in Section~\ref{sec:1.1}. The first result gives the expansion of
$H$ to all orders and the asymptotic behavior of its coefficients.

\begin{theorem}\label{thm:1}
There is a unique real sequence $(a_j)_{j\ge 0}$ with
\[
  H(d)=\sum_{j=0}^{k}a_jd^j+O_k(d^{k+1})\qquad(d\downarrow 0)
\]
for every fixed integer $k\ge 0$. There are a positive envelope $E(j)$ and a real phase $\Theta(j)$, specified in
Section~\ref{sec:7}, with
\begin{equation}\tag{1}\label{eq:1}
\begin{gathered}
  E(j)^{1/j}\sim j/(e\lambda\ln j),\qquad\qquad \Theta'(j)\sim -\pi/\ln j,\\
  a_j=(-1)^jE(j)\bigl\{\cos\Theta(j)+O((\ln j)^{30}/j)\bigr\},\\
  a_j^2-a_{j-1}a_{j+1}\sim \pi^2E(j)^2/(\ln j)^2.
\end{gathered}
\end{equation}
In particular
\begin{equation}\tag{2}\label{eq:2}
  \limsup_{j\to\infty}\frac{\ln j}{j}\abs{a_j}^{1/j}
  =\lim_{j\to\infty}\frac{\ln j}{j}\max\bigl\{\abs{a_j},\abs{a_{j+1}}\bigr\}^{1/j}=\frac{1}{e\lambda}.
\end{equation}
\end{theorem}

The conclusions also hold for the expansion of $H(q/(1+q))$ in $q$, with its own envelope and phase.
One coefficient can be small when the cosine is close to zero. Taking two adjacent orders in~\eqref{eq:2}
avoids this cancellation. In particular, for each fixed $d>0$ the terms $a_jd^j$ fail to tend to zero.
The error estimate in~\eqref{eq:1} is asymptotic. For example, $(\ln j)^{30}/j$ still exceeds $10^{28}$
at $j=10^6$, so the bound alone gives little numerical information at that order.

Equation~\eqref{eq:7.2} defines the envelope and phase for $d$ by taking $\eta=1$.
It uses the solution $X=X(j)$ of the saddle-point equation~\eqref{eq:7.1}
for an explicit entire function $\Phi$. Our next result concerns formal substitution.

\begin{theorem}\label{thm:2}
For any integer $m\ge 0$, let $A=\sum a_jd^j$ be the formal series in Theorem~\ref{thm:1} and set $\cD=
d\,\partial_d$. If $P$ is a nonzero convergent power series at the origin in $m+2$ variables, with real or complex
coefficients, then
\begin{equation}\tag{3}\label{eq:3}
  P(d,A-a_0,\cD A,\dots,\cD^mA)\ne 0
\end{equation}
as a formal series. No smoothness assumption on $H$ is required.
\end{theorem}

Section~\ref{sec:8.2} deduces from Theorem~\ref{thm:2} that the formal series $A$ is differentially transcendental
over the field of convergent meromorphic germs. The third result excludes a class of finite formulas for the
capacity near the noiseless endpoint. The structure $\Ranstarexp$ and the notion of definability are recalled in
Section~\ref{sec:1.3}.

\begin{theorem}\label{thm:3}
Suppose $V(d)$ is a real function definable on some $(0,\epsilon)$ in the real field with restricted
convergent generalized power series and the global exponential, $\Ranstarexp$, with arbitrary fixed real
parameters. There exist an integer $k\ge 1$ and a sign $\sigma\in\{-1,1\}$ such that
\begin{equation}\tag{4}\label{eq:4}
  \sigma\bigl(V(d)-C(1-d)\bigr)\ge d^k\quad\text{for all sufficiently small }\ d>0.
\end{equation}
The same conclusion holds with $H$ in place of capacity. In particular a finite-dimensional optimization
with a fixed number of alternating real quantifiers, definable constraints and a definable objective cannot
agree with capacity even along a sequence tending to the noiseless endpoint. This includes mutual
information on fixed finite alphabets with such transition probabilities. It leaves open constructions
using unrestricted oscillations, arbitrary probability measures or limits in an unbounded dimension.
\end{theorem}

The proof presented in Section~\ref{sec:9.1} uses the Main Theorem and Lemma~5.2 of
Rolin, Servi and Speissegger~\cite{RSS24}. All references to their preprint use version~2.
Theorems~\ref{thm:1} and~\ref{thm:2} are independent of this input. The Lean proof of
Theorem~\ref{thm:3} establishes the needed facts for the structure at hand within the library
accompanying this paper. Section~\ref{sec:9.3} discusses the scope of the obstruction.

\subsection{Relation to other work}\label{sec:1.3}

\textbf{The expansion at fixed order.}
Two earlier preprints state the existence part of Theorem~\ref{thm:1}.
The anonymous preprint~\cite[Theorems~1 and~2]{Anon26} describes a pressure approximation and
an expansion to each fixed order. Its capacity and binary entropy are measured in nats, so its
coefficients $\alpha_i$ correspond to $\lambda a_i$ here. There is also overlap in method.
Both approaches transfer a local function to the output by inverting thinning with signed
weights and pass from shrinking disks to fixed-order expansions
\cite[Sections~5 and~6.5]{Anon26}. Theorem~2 of that preprint leaves convergence open.
Its Theorem~3 addresses the loss at order $d^4$ of the particular renewal input
in Section~\ref{sec:1.1}, as conjectured in~\cite[Conjecture~VI.4]{KM13}.

In the archived 16~December draft, Mergen~\cite[Theorem~1, eq.~(12)]{Mer26} gives a fixed-order
expansion of $H(d)-1$ with a factorial bound $\abs{a_j}\le K^j j!$ for $j\ge1$.
Theorem~3(2) and Corollary~1 there concern divergence for a family of renewal inputs
and for the gap between a renewal rate and capacity. These conclusions do not decide convergence
for capacity, since leading terms can cancel in the difference of two divergent series.
Mergen explicitly leaves that question open in Section~VI.

Our proof uses no theorem from either preprint. The additional step needed to reach~\eqref{eq:1}
is to control a \emph{difference} of consecutive pressures on a complex disk closely enough
to preserve the dominant saddle contributions. That step yields a lower bound along adjacent
orders as well as an upper bound.

\textbf{Convergent representations.}
Zhang and Yang~\cite[Theorem~1]{ZY26} express capacity using a uniformly convergent series of
polynomials indexed by dyadic block lengths. Uniform convergence on a real interval permits no
general interchange of that summation with coefficient extraction at an endpoint.
Their representation is compatible with~\eqref{eq:2}.

\textbf{Analyticity of entropy rates.}
Series expansions in a small noise parameter have been studied for the entropy rate of hidden Markov processes.
Zuk, Kanter and Domany~\cite{ZKD05} compute such an expansion for a binary symmetric hidden Markov process and
discuss the convergence of the resulting series, and series expansions in two regimes, with their radii of
convergence, are studied in~\cite{ZDKA05}. Han and Marcus~\cite{HM06} prove that, under mild positivity
assumptions, the entropy rate of a hidden Markov chain varies analytically as a function of the parameters of
the underlying Markov chain. By Theorem~\ref{thm:1}, the expansion of $H$ at the
noiseless endpoint has radius of convergence zero. As noted in Section~\ref{sec:9.3}, this leaves open the
question of real analyticity on intervals bounded away from that endpoint.

\textbf{Limits on finite characterizations of capacity.}
Results of a negative kind are known for other channels, by methods from computability theory. Elkouss and
P\'erez-Garc\'{\i}a~\cite{EP18} show that memory effects can make the transmission capability of a communication
channel uncomputable. Boche, Schaefer and Poor~\cite{BSP20} show that the capacity of finite state channels is
not Banach--Mazur computable and conclude that a finite-letter entropic characterization is impossible.
Agarwal~\cite{Aga18} excludes a certain kind of finite-letter mutual information characterization for a class of
time-invariant Markoff channels. Theorem~\ref{thm:3} is of a different nature. It concerns a single channel near
one endpoint, and it excludes formulas that are definable in the o-minimal structure $\Ranstarexp$, by an argument on
asymptotic expansions.

\textbf{Differential transcendence.}
A function or a formal power series that satisfies no algebraic differential equation is called differentially
transcendental, or transcendentally transcendental in the terminology of Rubel's survey~\cite{Rub89}. The
classical example is Euler's Gamma function, by a theorem of H\"older~\cite{Hol86}. For formal power series
there is a classical restriction in the opposite direction. By Maillet's theorem~\cite{Mai03} (see~\cite{Mal89}, and the introduction
of~\cite{GG18} for the formulation used here), every formal power series solution $\sum_nc_nz^n$ of an equation
$F(z,u,\vartheta u,\dots,\vartheta^mu)=0$, where $F$ is a nonzero polynomial and $\vartheta=z\,d/dz$, satisfies
$\abs{c_n}\le AB^n(n!)^{\kappa}$ for some constants $A,B>0$ and $\kappa\ge 0$. The coefficients $a_j$ of
Theorem~\ref{thm:1} satisfy a bound of this form with $\kappa=1$, since \eqref{eq:1} gives
$\abs{a_j}\le j!$ for all large $j$. The size of the coefficients alone therefore does not contradict this necessary
condition, and Theorem~\ref{thm:2} cannot be obtained from a growth comparison of this kind. This is
why the proof in Section~\ref{sec:8} uses finer information: the logarithmic factor in the ratio
\eqref{eq:8.1} of successive values of the envelope, and a sequence of orders \eqref{eq:8.2} along which the
oscillating factor tends to one. This paragraph is meant as motivation only. It is not used in the proofs.

\textbf{O-minimality and Theorem~\ref{thm:3}.}
A function is \emph{definable} if its graph is given by a first-order formula in the language
of the structure, with real parameters. Each such formula uses finitely many parameters and
quantifiers. An expansion of the ordered real field is \emph{o-minimal} if all its definable subsets
of the line are finite unions of points and intervals~\cite{vdD98}. One example is $\Ranexp$,
with restricted analytic functions and global exponentiation~\cite[Corollary~5.13]{DMM94}.

To specify the larger structure, take any finite number $n$ of variables. On $[0,1]^n$ allow
the function $\sum_\alpha c_\alpha x^\alpha$, where $x^\alpha=\prod_{i=1}^n x_i^{\alpha_i}$
and $0^0=1$. The support lies in a product of well-ordered subsets of $[0,\infty)$, and
$\sum_\alpha\abs{c_\alpha}\rho^{\sum_i\alpha_i}<\infty$ for some $\rho>1$.
Extend each such function by zero off the box. Scaling gives the equivalent convention of
restriction to a smaller box inside a box of convergence. See~\cite[Section~4]{DS98} and
\cite[Section~2.1 and Definition~3.4]{RSS24}.

Adjoining these functions gives $\Ranstar$ and adjoining the global exponential as well gives
$\Ranstarexp$. Both are o-minimal~\cite{DS98,DS00,RSS24}. Rolin, Servi and
Speissegger~\cite{RSS24} construct a truncation-closed embedding of the field of one-variable
definable germs at $+\infty$ into a field of transseries (see also~\cite{DMM01}).
They use divergence of the Stirling series to exclude definability of Euler's Gamma function
on the positive half-line~\cite[Corollary~5.3(1)]{RSS24}. Section~\ref{sec:9} uses the divergent
series of Theorem~\ref{thm:1} in a related argument.

\subsection{Strategy of the proof and organization of the paper}\label{sec:1.4}

\textbf{How a long run becomes visible in a capacity coefficient.}
In this overview a \emph{mask} records which input positions are retained, \emph{thinning} is the passage from a
word to its random trace, a \emph{run} is a maximal constant subword, and a \emph{pressure} is the logarithm of a
growth factor; the precise definitions are in Sections~\ref{sec:1.5}, \ref{sec:2.2} and~\ref{sec:3}.
For a fixed input word the conditional entropy of the deletion mask, given the trace, is a sum of interactions
on intervals. Thinning can be inverted on polynomials in a finite word. Short interactions can
therefore be transferred to the output, where entropy maximization is an ordinary finite transfer-matrix
calculation. The essential feasibility check is that an inverse applied to the maximizing short-range
output produces positive probabilities on \textbf{all} input words. This check is needed only for a short auxiliary
memory.

We next let $N$ be the longest permitted output run. We compare successive pressures on disks of radius
approximately $(\ln N)/N$ in the complex $q$-plane. Each new run has a factor $2^{-N}$. Near the negative
real axis, the exponential of its interaction can be as large as $\exp(O(N/\ln N))$. Taking absolute values
before separating pure runs from interactions between runs would lose control of this second factor.
Two cancellations resolve the problem. A common preliminary deletion in a region of short runs rules
out simultaneous long excursions of two alignments. Inside a single long run an alternating binomial
sum acts as a high-order difference on the entropy of the possible run counts.

As a result, admitting run length $N$ changes the pressure by a single explicit term up to relative error
$O((\ln N)^{25}/N)$. A conjugate pair of saddle points controls its coefficient of order $j$. The sum over $N$ is
concentrated around $j/\lambda$. The rare words responsible for \eqref{eq:2} thus become longer with the order of the
coefficient. A power series of a single, fixed transfer matrix would miss them.

\textbf{Organization and dependencies.}
The paper is organized as follows.
\begin{itemize}[leftmargin=1.5em,itemsep=0.2\baselineskip,topsep=0pt]
\item Section~\ref{sec:2} passes from the channel to finite blocks and to interactions on intervals. It contains
  the finite coding inequality \eqref{eq:2.1}, the identities \eqref{eq:2.2}--\eqref{eq:2.4} for the mask entropy
  and the interaction $\psi$, and the bounds \eqref{eq:2.5} and \eqref{eq:2.6} on absolute weights.
\item Section~\ref{sec:3} proves Lemma~\ref{lem:3.1}, which identifies $\lambda H(d)$, up to an error that is
  exponentially small in the memory length $r$, with $p$ times the pressure of a transfer matrix with short memory. It uses
  \eqref{eq:2.1}--\eqref{eq:2.5} and the argument of Section~\ref{sec:2.3}, and only real $q$.
\item Section~\ref{sec:4} proves Lemma~\ref{lem:4.1}, which bounds the interaction between different runs on the
  complex disk \eqref{eq:3.1}. It relies on the definitions of Section~\ref{sec:2.2}.
\item Section~\ref{sec:5} computes the weight of a pure run, \eqref{eq:5.1}--\eqref{eq:5.3}, introduces the run
  cutoffs and the transfer matrix \eqref{eq:5.4}, and proves Lemma~\ref{lem:5.1} on the analytic pressure and the
  eigenfunctions of this matrix. The proof of Lemma~\ref{lem:5.1} uses \eqref{eq:2.5}, \eqref{eq:2.6},
  \eqref{eq:4.2}, the first line of \eqref{eq:4.1} and the construction of Section~\ref{sec:3}.
\item Section~\ref{sec:6} proves Proposition~\ref{prop:6.1}, the formula \eqref{eq:6.1} for the change in pressure
  when run length $N$ is admitted. It uses Lemma~\ref{lem:5.1}, all three lines of \eqref{eq:4.1}, the bound
  \eqref{eq:4.4}, the bounds \eqref{eq:2.5}, \eqref{eq:2.6} and the argument of Section~\ref{sec:2.3}.
  Section~\ref{sec:6.4} combines Proposition~\ref{prop:6.1} with Lemmas~\ref{lem:3.1} and~\ref{lem:5.1}. It gives
  the existence of the asymptotic expansion and the formula \eqref{eq:6.7} for its coefficients.
\item Section~\ref{sec:7} extracts the coefficients from \eqref{eq:6.7} by the saddle-point method, using
  \eqref{eq:5.2}, \eqref{eq:6.1} and \eqref{eq:6.6}, and proves Theorem~\ref{thm:1}.
\item Section~\ref{sec:8} deduces Theorem~\ref{thm:2} from Theorem~\ref{thm:1} together with \eqref{eq:7.2} and
  \eqref{eq:7.8}.
\item Section~\ref{sec:9} deduces Theorem~\ref{thm:3} from Theorem~\ref{thm:1} and the results of~\cite{RSS24}. It
  does not use Section~\ref{sec:8}.
\end{itemize}
In summary, the main statements depend on one another as follows. Lemma~\ref{lem:4.1} is used for
Lemma~\ref{lem:5.1} and for Proposition~\ref{prop:6.1}, and Lemma~\ref{lem:5.1} is used for
Proposition~\ref{prop:6.1}. Lemmas~\ref{lem:3.1} and~\ref{lem:5.1} and Proposition~\ref{prop:6.1} give
Theorem~\ref{thm:1}. Theorem~\ref{thm:1} gives Theorem~\ref{thm:2} and, together with the results
of~\cite{RSS24}, Theorem~\ref{thm:3}. The results of Section~\ref{sec:2} are used in Sections~\ref{sec:3}--\ref{sec:6}.

\subsection{Notation and conventions}\label{sec:1.5}

Throughout the proof positive constants denoted by $c,C$ may change from line to line. A subscript
indicates an allowed dependence. We use $C(p)$ for capacity only with its argument displayed. All disk
estimates are uniform for sufficiently large $N$ with the other indicated constants fixed.

As stated in Section~\ref{sec:1.1}, logarithms are natural and entropies are in nats except where bits are
specified. A word is a finite binary string, $\abs{w}$ is its length, $w_i^j=w_i\cdots w_j$, and $w_S$ is the
subword on a set $S$ of positions, read in increasing order. A run is a maximal constant subword, $0^k$ is the
word of $k$ zeros, a pure word is a word with a single run, and a mixed word is a word with at least two runs.
A fair word is a uniformly random word, and $\Efair$ is the expectation over fair words. The logarithm of a
growth factor is called a pressure.

The following two tables list the recurring parameters and objects, with the place where each is defined. They
only restate definitions made in the text.

\begingroup
\small
\setlength{\parskip}{0pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.51\linewidth}>{\raggedright\arraybackslash}p{0.18\linewidth}@{}}
\multicolumn{3}{@{}l}{\textbf{Parameters and scales}}\\
\toprule
Symbol & Meaning & Defined in\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning & Defined in\\
\midrule
\endhead
\bottomrule
\endfoot
$p$, $d=1-p$ & retention and deletion probability & Section~\ref{sec:1.1}\\
$q=d/(1-d)$ & so that $p=1/(1+q)$; complex in general, but only real $0\le q\le\delta_N$ is used in Section~\ref{sec:3} & Section~\ref{sec:1.1}\\
$\lambda=\ln 2$ & & Section~\ref{sec:1.1}\\
$\delta=\abs{q}$ & modulus of $q$ (Section~\ref{sec:8.1} uses the letter $\delta$ differently) & Section~\ref{sec:2.2}\\
$N$, $s=\ln N$ & $N$ is a large integer, the longest permitted output run & \eqref{eq:3.1}, Section~\ref{sec:1.4}\\
$B$ & constant in the radius $\delta_N$; fixed as $B=10$ in Section~\ref{sec:7.3} & \eqref{eq:3.1}\\
$\delta_N=(s+\ln\ln s+B)/N$ & radius of the disk in the $q$-plane & \eqref{eq:3.1}\\
$R=\lfloor s^9/2\rfloor$, $r=2R$ & cutoffs $\abs{S}\le R$ and $n\le r$ of the short interaction; $r$ is the history length of the short transfer matrix & \eqref{eq:3.1}\\
$K_0$ & constant in the length bound $n\le N+K_0N/s$ & Lemma~\ref{lem:4.1}\\
$K=\lceil C_0s\rceil$ & threshold for the number $a$ of deleted positions in Section~\ref{sec:4} & Section~\ref{sec:4.1}\\
$\varpi=2\delta/(1+2\delta)$ & deletion probability of the auxiliary experiment (denoted $\pi$ in the original draft) & Section~\ref{sec:4.1}\\
$Z=(1+2\delta)^n$ & mass of the auxiliary experiment & \eqref{eq:4.3}\\
$A_0$ & constant in the cutoffs $U_{N,l}$; chosen in Proposition~\ref{prop:6.1} & Section~\ref{sec:5.2}\\
$m=\lceil N+(A_0+1)N/s\rceil+2$ & history length of the matrix $K$ of \eqref{eq:5.4} & Section~\ref{sec:5.2}\\
$t\in[0,1]$ & permission factor for a run of length exactly $N$ & \eqref{eq:5.4}\\
$h_0=\lceil s^5\rceil$, $k_0=\lceil s^3\rceil$ & window length; parameter in the definition of bad windows & Lemma~\ref{lem:5.1}, Section~\ref{sec:6.3}\\
$N_*$ & starting index of the telescoping sum & Section~\ref{sec:6.4}\\
$j$, $S=\ln j$, $N_0=j/\lambda$ & order of the coefficient, and the associated scales & Section~\ref{sec:7}\\
$\eta\in\{0,1\}$ & $\eta=0$: expansion in $q$; $\eta=1$: expansion in $d$ & \eqref{eq:6.7}\\
\end{longtable}

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.51\linewidth}>{\raggedright\arraybackslash}p{0.18\linewidth}@{}}
\multicolumn{3}{@{}l}{\textbf{Functions and objects}}\\
\toprule
Symbol & Meaning & Defined in\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning & Defined in\\
\midrule
\endhead
\bottomrule
\endfoot
$C(p)$ & capacity in bits per input bit at retention probability $p$ & Section~\ref{sec:1.1}\\
$h_2$, $h=\lambda h_2$ & binary entropy in bits, and in nats & Sections~\ref{sec:1.1}, \ref{sec:2.2}\\
$H(d)=C(1-d)+h_2(d)$ & the function that is expanded; $H$ applied to random variables denotes entropy & Sections~\ref{sec:1.1}, \ref{sec:2.2}\\
$a_j$; $E(j)$, $\Theta(j)$ & coefficients of the expansion of $H(d)$; envelope and phase & Theorem~\ref{thm:1}, \eqref{eq:7.2}\\
$\cD=d\,\partial_d$ & Euler derivative & Theorem~\ref{thm:2}\\
$W_px$; $W_tf$ & random trace of $x$ at retention $p$; $W_tf(x)=\E f(W_tx)$, continued polynomially in $t$ & Sections~\ref{sec:2.1}, \ref{sec:2.2}\\
$M_n$ & maximal mutual information between an $n$-bit input and its trace & Section~\ref{sec:2.1}\\
$D=(D_i)$, $G(x)$, $b(x)$ & retention mask; $G(x)=H(D\mid W_px)$; $b(x)=I(D_1;D_n\mid W_px)$ & Section~\ref{sec:2.2}\\
$A=W_{1/p}G$, $\psi$, $\hat\psi$ & inverted mask entropy; its second endpoint difference; sum of absolute weights of $\psi$ & Section~\ref{sec:2.2}, \eqref{eq:2.4}\\
$\psi^{(r)}$, $A^{(r)}$, $g(x,b)$, $P^{(r)}$ & short interaction, its sum over intervals, the score of appending a bit, the short pressure & Section~\ref{sec:3}\\
$Q_b$, $Q$, $\pi$, $B_b$, $\mu[x]$ & normalized transition matrices, stationary row distribution, and the matrices and word probabilities of \eqref{eq:3.5} & Section~\ref{sec:3.2}\\
$A_k=A(0^k)$, $A_*(w)$ & weight of a pure run; $A(w)$ minus the weights of the runs of $w$ & Section~\ref{sec:4}\\
$c$, $m_c(T)$, $\cH(m)$, $J$ & count vector; weights for a preliminary deletion set $T$; entropy numerator; second difference of $A_*$ over a split $w=uvz$ & Section~\ref{sec:4.1}\\
$D_tF(k)$, $F(k)=\ln(k!)$, $w(v)$, $\Phi$, $\Psi$ & binomial thinning of $F$; weight function; the entire functions in the expansion \eqref{eq:5.2} of $A_N$ & Section~\ref{sec:5.1}\\
$\chi$, $U_{N,l}$, $\psi^*$, $B_0(w)$ & cutoff function and cutoffs; second endpoint difference of $A_*$; energy of a word & Section~\ref{sec:5.2}\\
$K$, $J_t$, $J_t^0$, $\lambda_K$, $P$, $\cP_N$ & transfer matrix, permission factors, leading eigenvalue, pressure $P=\lambda+\ln\lambda_K$, and $P$ for the cutoffs $U_N$ and $t=1$ & Section~\ref{sec:5.2}, \eqref{eq:5.4}\\
$a$ & the constant $\sum_{l\ge 2}2^{1-l}\Delta^2[k\ln k]_{k=l-2}$ & Section~\ref{sec:5.3}\\
$T=K^m$, $T_r$, $v$, $\ell$, $V$, $L$, $R_1$ & $m$-step operator, its short-range comparison operator, eigenfunctions and the functions of Lemma~\ref{lem:5.1} & Section~\ref{sec:5.3}\\
$F_N(q)=p(\cP_N-\cP_{N-1})$ & increment of $p$ times the pressure & \eqref{eq:6.1}\\
$D_e(x,y)$, $D_e^{(h)}$ & interaction across a run of $N$ copies of the symbol $e$, and its restriction to windows of length $h$ & Section~\ref{sec:6.2}\\
$c_{j,\eta}$ & coefficients of $\lambda H(q/(1+q))$ in $q$ ($\eta=0$) and of $\lambda H(d)$ in $d$ ($\eta=1$) & \eqref{eq:6.7}\\
$X=X(j)$, $R=\abs{X}$, $B_j$, $W_N$, $E_\eta$, $\Theta_\eta$, $G_N$ & solution of \eqref{eq:7.1}, its modulus, $B_j=j+X^2\Phi''(X)$, the function $W_N$, envelope and phase, and the factor $G_N$ & \eqref{eq:7.1}, \eqref{eq:7.2}, \eqref{eq:7.5}\\
$U_j=j^mE(j)$, $Y_i$, $Q_i$, $q_{ik}$ & weights and series in the proof of Theorem~\ref{thm:2} & Section~\ref{sec:8}\\
$\cR=\Ranstarexp$, $\varphi$, $y$, $Y$ & the structure of Theorem~\ref{thm:3}, the embedding of germs, the identity germ and its image & Section~\ref{sec:9}\\
\end{longtable}
\endgroup

\textbf{Letters with more than one meaning.} The paper reuses several letters with different meanings in different
sections. The reader should be aware of the following cases.
\begin{itemize}[nosep,leftmargin=1.5em]
\item $R$ is $\lfloor s^9/2\rfloor$ in \eqref{eq:3.1} and $\abs{X}$ from Section~\ref{sec:7} on; $R_1$ is a function in
  Lemma~\ref{lem:5.1}; $\cR$ is a structure in Section~\ref{sec:9}.
\item $D$ is the retention mask (Section~\ref{sec:2.2}), a fixed exponent (Lemma~\ref{lem:4.1} and the subscripts in
  $C_D$, $O_D$), the shift $D_b$ (Section~\ref{sec:3.2}), the binomial thinning $D_t$ (Section~\ref{sec:5.1}), an
  extension operator (Section~\ref{sec:5.3}) and the interaction $D_e$ (Section~\ref{sec:6.2}). The Euler derivative
  is written $\cD$.
\item $e$ is Euler's number, and in Section~\ref{sec:6.2} also a binary symbol; there $e^N$ is a run of $N$ copies of
  that symbol.
\item $a$ is the constant of Section~\ref{sec:5.3} and also the number of deleted positions in
  Sections~\ref{sec:2.3} and~\ref{sec:4}; $a_c$ is a number of main-run deletions (Section~\ref{sec:4.3}); $a_j$ are the
  coefficients of Theorem~\ref{thm:1}.
\item $A$ is the word function $W_{1/p}G$ and, in Theorem~\ref{thm:2} and Section~\ref{sec:8}, the formal series
  $\sum a_jd^j$; $A_k=A(0^k)$ is a run weight, while $A_0$ is the cutoff constant of Section~\ref{sec:5.2} and
  $A_1,A_2$ in Section~\ref{sec:1.1} are the constants of~\cite{KM13}.
\item $B$ is the constant of \eqref{eq:3.1}; other uses are $B_b$ and $B'$ (Section~\ref{sec:3.2}), $B_c$, $B_1$,
  $B_2$ (Sections~\ref{sec:4.3}, \ref{sec:4.4}), $B_0(w)$ (Section~\ref{sec:5.2}), $B_j$ (Section~\ref{sec:7}), a
  weight constant (Section~\ref{sec:8.1}) and the germ $B(y)$ (Section~\ref{sec:9.2}).
\item $\delta$ is $\abs{q}$, except in Section~\ref{sec:8.1}, where it is a small fixed number; $\delta_N$ is the
  radius in \eqref{eq:3.1}, and $\delta N$, $N\delta$ in Sections~\ref{sec:4} and~\ref{sec:5.1} are products of
  $\delta=\abs{q}$ and $N$.
\item $\pi$ is the number $\pi$ in Theorem~\ref{thm:1} and Section~\ref{sec:7}, and the stationary row distribution
  in Section~\ref{sec:3.2}. The deletion probability of the auxiliary experiment of Section~\ref{sec:4}, written
  $\pi$ in the original draft, is written $\varpi$ in this version.
\item $T$ is a preliminary deletion set (Section~\ref{sec:4}), the operator $K^m$ (Section~\ref{sec:5.3}; also
  $T_r$, $T_0$, $T_1$), the quantity $e^RL_0(R)$ (Section~\ref{sec:7.2}), a total weight $T_n$
  (Section~\ref{sec:8.1}) and a truncated series (Section~\ref{sec:9.2}).
\item $K$ is $\lceil C_0s\rceil$ in Section~\ref{sec:4} and the transfer matrix from \eqref{eq:5.4} on; $K_0$ and
  $K_B$ are constants.
\item $L$ is a length of a trace (Section~\ref{sec:3.1}), $N^{1/4}$ (Section~\ref{sec:4.2}), the function
  $L(x)=\ell(x)$ (Lemma~\ref{lem:5.1}), the integrals $L_k$ (Section~\ref{sec:7.1}) and an integer
  (Section~\ref{sec:8}).
\item $U$ denotes the cutoffs $U_{N,l}$ (Section~\ref{sec:5.2}), the weights $U_t$ (Section~\ref{sec:4.4}) and the
  sequence $U_j=j^mE(j)$ (Section~\ref{sec:8.1}); $V$ denotes a replacement trace (Section~\ref{sec:3.1}), the
  weights $V_t$ (Section~\ref{sec:4.4}), the function $V(y)$ of Lemma~\ref{lem:5.1} and the function $V(d)$ of
  Theorem~\ref{thm:3}.
\item $P$ is a pressure, a count vector (next to $Q$, in Section~\ref{sec:4}) and the power series of
  Theorem~\ref{thm:2}; $F$ is $\ln(k!)$ in Section~\ref{sec:5.1}, another function in Section~\ref{sec:4.4}, and
  $F_N$ is the increment \eqref{eq:6.1}; $E$ is an envelope, and an operator in Section~\ref{sec:5.3}; $S$ is a set
  of survivors in Sections~\ref{sec:2} and~\ref{sec:3} and $\ln j$ from Section~\ref{sec:7} on.
\item The letters $b$, $c$, $g$, $h$, $k$, $l$, $m$, $n$, $u$, $v$, $x$, $y$, $z$, $\mu$ and $\varepsilon$ are
  local and are redefined several times. For instance $b$ is an interaction, an appended bit, a number of blocks,
  a block length and a ratio; $h$ is the entropy $\lambda h_2$, the number $\sqrt{s}\ln s$, a period and a window
  length; $m$ is the history length of Section~\ref{sec:5.2}, the number $a-1$ in Section~\ref{sec:4.4} and the
  number of derivatives in Theorem~\ref{thm:2}; $X$ and $Y$ are an input and its trace in Section~\ref{sec:2}, while
  $X=X(j)$ is the saddle point of Section~\ref{sec:7} and $Y=\varphi(y)$ in Section~\ref{sec:9}.
\end{itemize}

\section{From the physical channel to interval interactions}\label{sec:2}

This section prepares the objects used in the rest of the proof. Section~\ref{sec:2.1} states the finite coding
inequality \eqref{eq:2.1}, which relates the capacity to the maximal mutual information $M_n$ of blocks of $n$
input bits. Section~\ref{sec:2.2} writes the conditional entropy of the deletion mask as a sum of interactions on
intervals, \eqref{eq:2.2}--\eqref{eq:2.3}, transfers these interactions to the output side by inverting the
thinning, \eqref{eq:2.4}, and bounds their absolute weights, \eqref{eq:2.5}. Section~\ref{sec:2.3} shows that the
average of a long interaction over uniformly random words is exponentially small, \eqref{eq:2.6}.

\subsection{A finite coding inequality}\label{sec:2.1}

For $0\le p\le1$ let $W_px$ denote a random trace of $x$. A rate $R$ in bits per input bit is
attainable if for each $\epsilon>0$ and all sufficiently large $n$ there are at least $2^{nR}$
messages, a deterministic encoder into $\{0,1\}^n$ and a decoder on binary words with error
probability at most $\epsilon$ for every message. The decoder sees only the trace.
Let $C(p)$ be the supremum of these rates. In nats put $M_n=\max_{P_X}I(X;W_pX)$ for inputs of
length $n$. The finite simplex is compact and mutual information is continuous, so this maximum
is attained. For $n\ge1$ we use
\begin{equation}\tag{2.1}\label{eq:2.1}
  0\le M_n-n\lambda C(p)\le \ln(n+1).
\end{equation}
This is the finite-block estimate in~\cite[Theorems~3 and~5 and eq.~(7), arXiv version]{CR21},
with the change of units made explicit. We include a direct proof.

\begin{proof}[Direct proof of {\eqref{eq:2.1}}]
Fix $n$ and write an arbitrary input length as $bn+r$, $0\le r<n$.
Give the receiver the boundaries between block traces. Subadditivity of output entropy
and conditional independence given the input bound the resulting mutual information by
$bM_n+r\lambda$. For $M$ equiprobable messages and average error at most $\epsilon$,
Fano's inequality~\cite[Section~2.10]{CT06} gives
$(1-\epsilon)\ln M\le bM_n+r\lambda+\ln 2$. First let $b\to\infty$, then $\epsilon\downarrow0$.
This proves the left inequality.

For the other direction assume $M_n>\ln(n+1)$, since otherwise the claim is immediate.
Fix $\gamma>0$ with $D=M_n-\ln(n+1)-2\gamma>0$.
Draw $\lfloor e^{bD}\rfloor$ codewords independently. Each consists of $b$ independent
maximizing $n$-blocks and a fixed $r$-bit suffix. Let $P$ denote the output law for one
maximizing block. For each proposed split of the trace into $b$ words of lengths at most $n$
and a suffix of length at most $r$, score the first $b$ words by summing
$\ln(\Pr\{W_px=y\}/P(y))$ over the proposed block pairs $(x,y)$.
Ignore splits containing an output outside the support of $P$ in these blocks.
Accept a message if some split scores at least $b(M_n-\gamma)$.
Decode a unique accepted message and use a fixed default otherwise.

The true split passes with probability tending to one by the law of large numbers.
For a fixed trace and split, the exponential of a fresh codeword's score has mean one,
by averaging its numerator over the input law in each block. Hence the probability that
any wrong message passes is at most
$e^{bD}(n+1)^b(r+1)e^{-b(M_n-\gamma)}\le n e^{-b\gamma}$.
A deterministic code therefore has vanishing average error, uniformly over the finitely many
remainders $r$. Retaining a half of its messages with the smallest errors gives vanishing
maximal error with negligible rate loss. Every rate below $D/(n\lambda)$ is attainable.
Letting $\gamma\downarrow0$ proves the right inequality.
\end{proof}

The information-density threshold is the one underlying Feinstein's bound~\cite{Fei54},
as stated in~\cite[Theorem~1]{VH94}. The extra counting factor accounts for the unknown
block boundaries.

\subsection{Inverting the mask entropy}\label{sec:2.2}

For a fixed word $x$ of length $n$, let $D=(D_i)_{1\le i\le n}$ be the retention mask and use the following functions
of $x$,
\[
  G(x)=H(D\mid W_px),\qquad b(x)=I(D_1;D_n\mid W_px)\quad(n\ge 2).
\]
Here and below $H$ applied to random variables denotes entropy. Take $b=0$ on shorter words and $h=
\lambda h_2$. With $x_i^j=x_i\cdots x_j$,
\begin{equation}\tag{2.2}\label{eq:2.2}
  \sum_{j=2}^{n}b(x_1^j)=H(D_1\mid W_px)\le h(d),\qquad G(x)=\sum_{1\le i<j\le n}b(x_i^j).
\end{equation}
\begin{proof}[Proof of {\eqref{eq:2.2}}]
Revealing $D_j$ at the last position of $x_1^j$ tells us how to remove that position's contribution to its
trace. Thus $b(x_1^j)$ is the increment in the conditional entropy of $D_1$ on appending $x_j$. The single-letter
mask is determined by the trace. The second identity follows by the chain rule~\cite[Section~2.5]{CT06}, revealing $D_i$ from left
to right.
\end{proof}
The first identity also holds in reverse order. For any random $n$-letter input $X$ independent of
the mask $D$, with trace $Y=W_pX$, we have
\begin{equation}\tag{2.3}\label{eq:2.3}
  I(X;Y)+nh(d)=H(Y)+\E G(X).
\end{equation}
For a word function $f$ put $W_tf(x)=\E f(W_tx)$ and extend the finite sum polynomially to complex
$t$. Independent thinning gives $W_aW_t=W_{at}$. Define $A=W_{1/p}G$ and let $\psi(w)$ be its second endpoint
difference,
\[
  \psi(w)=A(w)-A(w_2^n)-A(w_1^{n-1})+A(w_2^{n-1}),\quad n=\abs{w}\ge 2.
\]
We take $\psi=0$ on shorter words. Reversing the order of summation in \eqref{eq:2.2}, the preliminary thinning
outside a selected interval sums to one. Hence
\begin{equation}\tag{2.4}\label{eq:2.4}
  \psi(w)=\sum_{\substack{S\subseteq[1,n]\\ 1,n\in S}}(1+q)^{\abs{S}}(-q)^{n-\abs{S}}b(w_S),\qquad
  A(w)=\sum_{1\le i<j\le n}\psi(w_i^j).
\end{equation}
The word $w_S$ is read in increasing order. Given a trace, every compatible mask has the same probability.
Thus $b$ on a word of length $k$ is a homogeneous polynomial of degree $k$ in $(p,d)$ with nonnegative
coefficients obtained from conditional mutual informations at the individual traces. In \eqref{eq:2.4} the factor
$(1+q)^k$ cancels the denominators, giving a polynomial in $q$.

Put $\delta=\abs{q}$ and denote by $\hat\psi$ the sum of absolute weights in \eqref{eq:2.4}, after expanding $b$ with its nonnegative
coefficients and clearing denominators but before cancellation between survivor sets. It equals $(1+2\delta)^n$
times the expected $b$ at retention $1/(1+\delta)$ on a preliminary thinning at retention $(1+\delta)/(1+2\delta)$,
with the integrand zero unless both endpoints survive that preliminary thinning. Coupling all suffixes
of length at most $r$ by the same thinning gives
\begin{equation}\tag{2.5}\label{eq:2.5}
  \sum_{\text{suffixes of length at most }r}\hat\psi\le(1+2\delta)^rh\bigl(\delta/(1+\delta)\bigr).
\end{equation}
This uses the reversed form of \eqref{eq:2.2} on the preliminary survivors. The same estimate holds for prefixes. In \eqref{eq:2.5} the length $r$ is arbitrary: the letter $r$ is fixed only from \eqref{eq:3.1} on, and
\eqref{eq:2.5} is also applied below with other lengths in place of $r$.

\subsection{A pair of conditional alignments}\label{sec:2.3}

For a uniform random word $w$ of length $n$ and $0\le\delta\le1/100$ we have
\begin{equation}\tag{2.6}\label{eq:2.6}
  \Efair\hat\psi(w)\le 2^{-n}\exp\bigl\{C\sqrt{\delta}\,n+C\ln(n+1)\bigr\}.
\end{equation}
\begin{proof}[Proof of {\eqref{eq:2.6}}]
Fix a word of length $k\ge2$ and a trace of positive probability. Draw two independent masks from their law
conditional on this trace. Call an internal cut a meeting if the numbers of survivors to its left agree. If
a meeting occurs, exchange the suffixes of the masks at the first meeting. The operation preserves the
common trace, conditional weights and first meeting. The covariance of the two endpoint bits of a mask
is half the mean product of the first and last bit differences of two masks. On meeting, that product
changes sign under the exchange. For two binary variables the total variation distance of the joint law
from the product is twice the absolute covariance. It follows that this distance is at most the conditional
probability of no meeting.

Without a meeting the differences of survivor counts on internal cuts are strictly of one sign, since they
change by at most one. Matched survivor indices are strictly ordered in the same direction. If each mask
deletes $a$ positions, their $k-a$ matching constraints form a forest on the original positions. Orient each
edge towards the larger index. The in- and out-degrees are at most one and there is no directed cycle.
In particular these constraints have fair-word probability $2^{-(k-a)}$.

At retention $1/(1+\delta)$ the marginal probability of a specified first mask deleting $a$ positions is at most
$\delta^a$. Dropping the conditional probabilities of the second mask gives the following upper bound on the
average probability of no meeting,
\[
  2^{-k}\sum_{a=0}^{k}\binom{k}{a}^{2}(2\delta)^a\le 2^{-k}(1+\sqrt{2\delta})^{2k}.
\]
Let $u$ be the conditional total variation distance above. For two laws on four points at
distance $u$, a maximal coupling bounds the absolute entropy difference by
$h(u)+u\ln 3\le F(u)$, where $F(u)=u\ln(4e/u)$ and $F(0)=0$
\cite{Zha07,Aud07,Sas13}. Indeed, describe the disagreement indicator and, on disagreement,
which of the three other values occurred. Apply this bound to the joint endpoint law and the
product of its marginals. Their entropy difference is the mutual information at the given trace.

Average over both the fair word and its trace. Since $F$ is concave and increasing on $[0,1]$,
Jensen's inequality bounds the mean of $b$ by $F(\E u)\le F(\rho^k)$ with
$\rho=(1+\sqrt{2\delta})^2/2$. Our choice of $\delta$ gives $1/2\le\rho<1$, hence
$F(\rho^k)\le C(k+1)\rho^k$. For $k<2$ the interaction is zero.
Summing over preliminary survivor sets in~\eqref{eq:2.4} with weight
$\delta^{n-k}(1+\delta)^k$ and dropping the endpoint restrictions now gives the bound
\[
  C(n+1)\Bigl(\delta+\frac12(1+\delta)(1+\sqrt{2\delta})^2\Bigr)^{n}.
\]
This proves \eqref{eq:2.6}.
\end{proof}
The same argument applies to any subsum of the absolute weights.

\section{A feasible transfer matrix for the short interactions}\label{sec:3}

This section proves Lemma~\ref{lem:3.1}. Up to an error that is exponentially small in the memory length $r$, the
lemma identifies $\lambda H(d)$ with $p$ times the pressure $P^{(r)}$ of a finite transfer matrix, which is built from
the interactions of range at most $r$. The parameters $N$, $s$, $\delta_N$, $R$ and $r$ fixed in \eqref{eq:3.1} are
used in Sections~\ref{sec:4}--\ref{sec:7}; from Section~\ref{sec:7} on the letter $R$ has another meaning. The proof uses \eqref{eq:2.1}--\eqref{eq:2.5} and the argument of
Section~\ref{sec:2.3}. It consists of a truncation estimate \eqref{eq:3.3}, an upper bound
(Section~\ref{sec:3.1}) and a lower bound (Section~\ref{sec:3.2}).

Take a large integer $N$, put $s=\ln N$, and fix a constant $B$. We work on the disks
\begin{equation}\tag{3.1}\label{eq:3.1}
  \abs{q}\le\delta_N=\frac{s+\ln\ln s+B}{N},\qquad R=\lfloor s^9/2\rfloor,\quad r=2R.
\end{equation}
In this section only $0\le q\le\delta_N$ will be used. Keep in \eqref{eq:2.4} the terms with $\abs{S}\le R$ and $n\le r$. Write
$\psi^{(r)}$ for the resulting interaction and $A^{(r)}$ for its sum over all intervals. The score for appending a bit $b$
after a history $x$ of length $r$ is
\[
  g(x,b)=A^{(r)}(xb)-A^{(r)}(x).
\]
A history is updated by dropping its first letter and appending the new bit. Give this transition weight
$e^{g(x,b)}$. Denote the logarithm of the Perron root~\cite[Part~I]{Sen06} of the resulting matrix by $P^{(r)}$. We call the logarithm
of a growth factor a pressure.

\begin{lemma}\label{lem:3.1}
There is $c>0$ such that, uniformly in the stated real range,
\begin{equation}\tag{3.2}\label{eq:3.2}
  \abs{\lambda H(d)-pP^{(r)}}\le Ce^{-cr}.
\end{equation}
\end{lemma}

\textbf{Proof of Lemma~\ref{lem:3.1}.} The proof occupies the rest of this section and ends at the end of
Section~\ref{sec:3.2}. We begin with a truncation estimate.

First apply $W_pW_{1/p}=I$ to the sum in \eqref{eq:2.2} restricted to intervals of length at most $R$. In \eqref{eq:2.4} this is
exactly the constraint $\abs{S}\le R$ before imposing the second cutoff. We claim that every length $n$ word
$x$ satisfies
\begin{equation}\tag{3.3}\label{eq:3.3}
  \Biggl\lvert\,\E A^{(r)}(W_px)-\sum_{\substack{i<j\\ j-i+1\le R}}b(x_i^j)\Biggr\rvert\le Cne^{-cR}.
\end{equation}
Every omitted interval of length $l>2R$ with $k\le R$ preliminary survivors has $u=l-k>R$.
Multiply the absolute weight by $2^u$. Since $qR=o(1)$ and $b\le\lambda$, at each possible
right endpoint the increased sum is bounded by
\[
  \lambda\sum_{k\le R}(1+q)^k\sum_{u\ge 0}\binom{k+u}{k}(2q)^u=\lambda\sum_{k\le R}\frac{(1+q)^k}{(1-2q)^{k+1}}=O(R).
\]
Restoring the factor $2^{-R}$ proves \eqref{eq:3.3}.

\subsection{Upper bound from a single optimal finite input}\label{sec:3.1}

This subsection proves the upper bound in \eqref{eq:3.2}. The input is a distribution attaining $M_n$ for a
suitable block length $n$. The key step is the bound \eqref{eq:3.4} on the probability of a pattern in a window.

Set $n=\lceil e^{\varepsilon R}\rceil$, where $\varepsilon>0$ is a small fixed number, and use an input attaining $M_n$. For any fixed window
of length $k$, the probability $\omega$ of any specified word satisfies
\begin{equation}\tag{3.4}\label{eq:3.4}
  \omega\le e(n+1)(k+1)e^{-k\lambda C(p)}.
\end{equation}
\begin{proof}[Proof of {\eqref{eq:3.4}}]
Let $X$ be the original word, $J$ the indicator of the prescribed pattern, and $Z$ an
independent length-$k$ word attaining $M_k$. Use $(X,Z)$ as the message in two experiments
with the same mask. Transmit $X$ in the first. In the second replace the window by $Z$
when $J=1$. In both experiments reveal $J$ and, on occurrence, the number of survivors
before the window and the number $L$ in the window. Denote these extra data by $S$.

If $J=0$ the two experiments coincide. If $J=1$, the data allow the receiver to separate
the two outside trace pieces from the middle trace. The old middle trace need not be
determined by $L$. For example, either bit of $01$ can be the sole survivor. What matters
is that on occurrence the old middle trace depends only on the window mask, which is
independent of $(X,Z)$ and the outside mask. Conditioning further on $L$, a function of
the window mask, preserves this product decomposition. Thus the old middle trace carries
zero additional message information given $S$ and the outside pieces.

For the new middle trace $V=W_p Z$, the pair $(Z,V)$ is independent of $X$ and the
outside mask. Since $L$ is read from $V$ and is independent of $Z$, the gain on occurrence,
averaged over the lengths, is $I(Z;V\mid L)=I(Z;V)=M_k$. The outside pieces and side
information have the same joint law with the message in the two experiments.
The chain rule therefore gives an increase of $\omega M_k$ in augmented mutual information.

Without $S$ the original mutual information equals $M_n$ and the new one is at most $M_n$,
by data processing through the transmitted word. Supplying $S$ increases the new value by
at most $H(S)$ and cannot decrease the original value. Charging $H(S)$ just once gives
\[
  \omega M_k\le h(\omega)+\omega\ln((n+1)(k+1)).
\]
For $\omega>0$, divide by $\omega$ and use $h(\omega)\le\omega\ln(e/\omega)$ and
$M_k\ge k\lambda C(p)$ from~\eqref{eq:2.1}. For $\omega=0$ there is nothing to prove.
\end{proof}

Fair independent input gives $C(p)\ge p-h_2(d)$ by revealing the mask and subtracting
its entropy. Thus $\lambda C(p)$ tends to $\lambda$ uniformly in the stated range.
For $k>R$ the logarithm of the prefactor in~\eqref{eq:3.4} is at most
$2\varepsilon R+O(1)$, since $k\le n$. Taking $\varepsilon$ small gives a common bound
$e^{-c_0 k}$ on the probability of each specified word for some $c_0>0$.

Apply the conditional two-mask experiment of Section~\ref{sec:2.3} to this window.
Choose $0<\tau<1/2$ with $2h(\tau)+\lambda\tau<c_0$.
Each posterior draw has the original mask law after averaging over the trace, so the
probability of more than $\tau k$ deletions in either draw is exponentially small,
uniformly for large $N$. Otherwise there are at most $e^{2kh(\tau)}$ mask pairs.
Without a meeting the forest has at most $\tau k$ components, leaving at most
$2^{\tau k}$ compatible words per pair. Multiplication by $e^{-c_0 k}$ thus gives
an exponentially small probability of no meeting. The same concavity bound as before
costs only a factor $O(k+1)$. With at most $n$ positions for each length, summing gives
\[
  \sum_{j-i+1>R}\E b(X_i^j)=O(ne^{-cR}).
\]
By \eqref{eq:2.5}, $G_0=\sup\abs{g}=O(s^2/N)$, also for the absolute sum defining $g$. If $v$ is a positive right Perron
vector, then $\max v/\min v\le e^{2rG_0}$. Indeed after $r$ steps a given appended word takes every starting
history to the same state and the ratio of the two path weights is at most $e^{2rG_0}$.
For an appended word of length $l$, replacing the free left boundary by a fixed history
changes at most the first $r$ scores, each by at most $2G_0$. With fixed history the sum
of path weights is at most $e^{lP^{(r)}}\max v/\min v$ by the Perron equation. Hence
\[
  \sum_{\abs{y}=l}e^{A^{(r)}(y)}\le e^{lP^{(r)}+4rG_0}.
\]
Gibbs' inequality (the nonnegativity of relative entropy; see~\cite[Section~2.6]{CT06}), conditional on trace
length, gives
\[
  H(Y)+\E A^{(r)}(Y)\le\ln(n+1)+npP^{(r)}+4rG_0.
\]
Combining this with \eqref{eq:2.1}, \eqref{eq:2.3}, \eqref{eq:3.3} and the tail estimate proves the upper bound in \eqref{eq:3.2}.

\subsection{An actual input attaining the short pressure to the required order}\label{sec:3.2}

This subsection proves the lower bound in \eqref{eq:3.2}. It constructs an input process whose trace has the
stationary law defined by the normalized transfer matrix. The point to be checked is that the input
probabilities, which are defined through a signed inverse, are positive.

Normalize each weighted transition by multiplying by $e^{-P^{(r)}}v(\text{new})/v(\text{old})$. Write $Q_b$ for the matrix
of normalized transitions appending $b$, put $Q=Q_0+Q_1$, and let $\pi$ be the stationary row distribution.
Consider
\begin{equation}\tag{3.5}\label{eq:3.5}
  B_b=(pI+dQ)^{-1}Q_b,\qquad \mu[x]=\pi B_{x_1}\cdots B_{x_l}\one.
\end{equation}
This is where positivity of a signed inverse must be checked. We prove it by considering products of
length $r$.

Let $D_b$ be the deterministic shift appending $b$. For matrices use maximum absolute row sum norm. The
bound on $v$, together with $\abs{P^{(r)}-\lambda}\le G_0$, gives
\[
  \norm{2Q_b-D_b}_\infty=O(rG_0),\qquad \bigl\lVert(pI+dQ)^{-1}-I\bigr\rVert_\infty=O(d).
\]
For any word of length $l\le r$, denoting the corresponding products by $B_x,D_x$, we conclude that
\begin{equation}\tag{3.6}\label{eq:3.6}
  \bigl\lVert 2^lB_x-D_x\bigr\rVert_\infty=O(r^2G_0+rd)=o(1).
\end{equation}
For instance, expanding the perturbed product bounds the norm of the difference by $(1+O(rG_0+
d))^r-1$ with a nonnegative implicit error bound.

Every signed row of mass one and absolute sum at most two is sent by $D_x$ for $\abs{x}=r$ to the unit mass
at $x$. By \eqref{eq:3.6}, multiplication by $2^rB_x$ therefore gives a row of positive mass, still of absolute sum at
most two after normalization. A last shorter product also has positive mass since $D_x\one=\one$ for every $x$.
Starting from $\pi$ and iterating proves strict positivity in \eqref{eq:3.5} on arbitrary words. The matrix $B'=B_0+
B_1$ preserves $\one$ and $\pi$, so these probabilities are consistent and stationary.

The Neumann series gives $\norm{B'}_\infty\le(p-d)^{-1}$. For large $N$ we have $d<1/3$,
so $d\norm{B'}_\infty<1$. Summing over the geometric numbers of deleted positions before
each survivor is therefore absolutely convergent at the matrix level. It gives the output matrices
\[
  p(I-dB')^{-1}B_b=Q_b.
\]
Thus the infinite output has precisely the desired stationary law.
Couple the trace of the first $n$ input letters and the first $m=\lfloor pn\rfloor$ letters
of this output by using the same infinite word and mask. One is a prefix of the other.
For the random trace length $L_n$ we have
$\E\abs{L_n-m}\le\sqrt{npd}+1$. To describe either word given the other it suffices to
supply $L_n$ and any missing suffix. Each conditional entropy is at most
$\ln(n+1)+\lambda\E\abs{L_n-m}$, which also bounds the absolute entropy difference.
Appending a letter changes $A^{(r)}$ by at most $G_0$ if $G_0$ is taken to bound the absolute
sum of scores as above. The difference of expected energies is thus bounded by
$G_0\E\abs{L_n-m}$. Both errors are $o(n)$ for fixed $N$.

The output entropy rate plus the stationary mean of $g$ equals $P^{(r)}$. This follows by taking logarithms of
the normalized one-step probabilities, since the $\ln v$ terms cancel in the stationary average and the last $r$
output symbols specify the history. By \eqref{eq:2.2}, the omitted interactions on the input side are nonnegative.
Now \eqref{eq:2.1}, \eqref{eq:2.3} and \eqref{eq:3.3} give the lower bound in \eqref{eq:3.2}. This proves Lemma~\ref{lem:3.1}.\qed

\section{Separating one long run from the rest of a word}\label{sec:4}

This section proves Lemma~\ref{lem:4.1}. The lemma bounds, on the complex disk \eqref{eq:3.1}, the part $A_*$ of
the word function $A$ that is not accounted for by the individual runs. It is used in Section~\ref{sec:5.2}
(first line of \eqref{eq:4.1}) and in Section~\ref{sec:6.2} (all three lines, together with the coarse bound
\eqref{eq:4.4}). The proof relies on the definitions of Section~\ref{sec:2.2}. Its two main devices are the
cancellations announced in Section~\ref{sec:1.4}: a preliminary deletion set that is common to all alignments of a
trace, and an alternating binomial sum inside a single long run.

We return to complex $q$. All entropy expressions below that involve positive counts are evaluated before
multiplication by the complex weights. A run is a maximal constant subword. Put
\[
  A_k=A(0^k)=A(1^k),\qquad A_*(w)=A(w)-\sum_{I}A_{\abs{I}},
\]
where $I$ ranges over the runs of $w$.

\begin{lemma}\label{lem:4.1}
Suppose $\abs{q}\le\delta_N$ as in \eqref{eq:3.1} and $n=\abs{w}\le N+K_0N/s$ for fixed $K_0>0$. For any fixed
$D>0$ the following estimates hold. In the last two estimates $g$ is the length of one specified run and
$l=n-g$.
\begin{equation}\tag{4.1}\label{eq:4.1}
\begin{aligned}
  &\abs{A_*(w)}\le C_D\,N/s^D,\\
  &\abs{A_*(w)}\le C_D(l+1)/s^D(g\ge N/100),\\
  &\abs{A_*(w)}\le Cs^{22}/N\qquad\quad(l\le 3s^5).
\end{aligned}
\end{equation}
The constants may depend on $K_0,B$. In the third line there is no lower bound on $g$.
\end{lemma}

\textbf{Proof of Lemma~\ref{lem:4.1}: organization.} The proof occupies Sections~\ref{sec:4.1}--\ref{sec:4.4}.
Section~\ref{sec:4.1} expresses $A_*$ through the counts of survivors in each run, \eqref{eq:4.2}, and derives the
coarse bound \eqref{eq:4.4}. Section~\ref{sec:4.2} proves the first line of \eqref{eq:4.1} for words in which all
runs are shorter than $N/100$. Section~\ref{sec:4.3} proves the second line and, with it, the first line in the
remaining case. Section~\ref{sec:4.4} proves the third line.

\subsection{The count of survivors in each run}\label{sec:4.1}

Let the run lengths be $l_i$. Given a trace $y$, a feasible count vector $c$ specifies $c_i$ survivors from run $i$,
in order, reading exactly $y$. Put $r_i=l_i-c_i$ and $a=\sum_i r_i=n-\abs{y}$. For a preliminary deletion set $T$
with $t_i$ positions in run $i$ define
\[
  m_c(T)=\prod_i\binom{l_i-t_i}{c_i},\qquad f(v)=v\ln v,\qquad
  \cH(m)=f\Bigl(\sum_c m_c\Bigr)-\sum_c f(m_c)
\]
with $f(0)=0$ and out-of-range binomial coefficients zero. Then
\begin{equation}\tag{4.2}\label{eq:4.2}
  A_*(w)=\sum_y q^a\sum_T(-1)^{\abs{T}}\cH(m(T)).
\end{equation}
\begin{proof}[Proof of {\eqref{eq:4.2}}]
First take $q>0$ and fix $T$. In the word left after preliminary deletion keep the original
run labels, even if neighboring pieces have merged. At trace $y$ put $M=\sum_c m_c(T)$.
When $M>0$ the conditional distribution of $c$ is $m_c(T)/M$. Given $c$, the choices of
sites within the labeled runs are independent and uniform. The entropy chain rule splits
the mask entropy at $y$ into $\cH(m(T))/M$ and the mean of $\ln m_c(T)$.

Each of the $M$ embeddings has physical probability $p^{|y|}d^{a-|T|}$.
Multiplying by the inverse-thinning weight $(1+q)^{n-|T|}(-q)^{|T|}$ gives exactly
$(-1)^{|T|}q^a$ per embedding. The factor $M$ thus cancels the denominator in the count
entropy term. In the other term expand $\ln m_c(T)$ as a sum over runs. Averaging over
all traces and counts in a fixed run gives the expected logarithm of the number of ways
to choose its survivors, precisely the mask entropy for that shortened constant word.
All preliminary weights outside the run sum to one. Inversion within each run therefore
gives $\sum_i A_{l_i}$. Subtracting it leaves~\eqref{eq:4.2}. Both sides are polynomials,
so the identity holds for complex $q$.
\end{proof}

If $w=uvz$ with both cuts at run boundaries, put
\[
  J=A_*(w)-A_*(uv)-A_*(vz)+A_*(v).
\]
The same sum gives $J$ upon replacing $\cH(m)$ by $\bigl(\sum_c m_c\bigr)I(P;Q)$, where $P,Q$ are the count vectors on
the runs of $u,z$ under normalized weights $m_c$. Here and below, a \emph{table} is the family of weights $(m_c(T))_c$ attached to one pair $(y,T)$ of a trace and a
preliminary deletion set. A table of total weight zero contributes zero. Indeed before
inversion the corresponding endpoint difference of $G$ is the conditional mutual information between the
masks on $u$ and $z$ given the full trace. Revealing either mask strips off its part of that trace. Conditional
on the counts the within-run choices supply no additional information about the opposite side.

In absolute weights the following experiment computes sums over individual embeddings and $T$.
Delete positions independently with probability $\varpi=2\delta/(1+2\delta)$ and place each deleted position in $T$
independently with probability $1/2$. Multiply by the mass
\begin{equation}\tag{4.3}\label{eq:4.3}
  Z=(1+2\delta)^n\le CN^2(\ln s)^2.
\end{equation}
Equivalently, $\binom{l_i}{t_i}\binom{l_i-t_i}{c_i}=\binom{l_i}{r_i}\binom{r_i}{t_i}$. Fix $K=\lceil C_0s\rceil$ with $C_0$ sufficiently large. The terms with $a>K$
contribute at most $N^{-20}$ in absolute value by the binomial tail, \eqref{eq:4.3} and the entropy bound $n\lambda$. For
$a\le K$ every table has total mass at most $\binom{n}{a}\le e^{Cs^2}$. Removing any part of its integer weights changes
either entropy numerator or mutual information numerator by at most $Cs^2$ times the removed mass. To
verify this, express the numerator as a signed sum of $f$ of the total mass and of the relevant marginal
counts. One unit of removal affects one term of each type, and consecutive differences of $f$ in the stated
integer range are $O(s^2)$.

In Sections~\ref{sec:4.2}--\ref{sec:4.4} probabilities refer to this auxiliary experiment.
We call the absolute change from discarding entries the \emph{removal cost}.
For $a\le K$ the preceding removal estimate bounds the change in~\eqref{eq:4.2} or in $J$
by $Cs^2Z$ times the discarded probability. We account for the $a>K$ tail once, before
the remaining restrictions.

Call an adjacent pair of runs a conflict if both have a deletion and one is deleted entirely. Whenever a
trace has two distinct count vectors, every vector for it has a conflict. We refer to this statement as the
conflict criterion.
\begin{proof}[Proof of the conflict criterion]
Ignore $T$ and compare
a given vector with the leftmost greedy embedding. At their first differing run the given vector takes
fewer symbols, and the next required symbol has the current color. Thus the given vector deletes the
whole next run. The rightmost embedding gives the reversed assertion. A count vector with no conflict
agrees with both greedy count vectors. All other feasible embeddings have their cumulative counts
between the two, so their count vectors coincide as well.
\end{proof}
A conflict has a witness consisting of one
deleted position in a run and the first position of a fully deleted neighboring run. There are at most $2n$
choices. This proves for both \eqref{eq:4.2} and $J$ the coarse bound
\begin{equation}\tag{4.4}\label{eq:4.4}
  N^{-20}+Cs^2Zn\varpi^2.
\end{equation}

\subsection{Words with no run as long as \texorpdfstring{$N/100$}{N/100}}\label{sec:4.2}

If $n\le .95N$ or $\delta N<s/2$ (recall $\delta=\abs{q}$), \eqref{eq:4.4} gives the first line of \eqref{eq:4.1}. Otherwise split the word at run boundaries
closest to positions $.4N$ and $.6N$. The resulting $u,v,z$ have $\abs{v}\ge .18N$. The three terms for $uv,vz,v$
satisfy the required estimate by \eqref{eq:4.4}. We bound $J$.

Work only with traces admitting multiple count vectors. Remove all vectors with two conflicts having
no run in common. The probability cost before multiplying by $Z$ is at most $4n^2\varpi^4$. At any later stage, if
the remaining $P,Q$ are both nonconstant, there must be two retained vectors differing on both $P$ and $Q$.
Indeed, given a pair differing on $P$ but agreeing on $Q$, a third vector with different $Q$ differs in $P$ from at
least one of the first pair. For such a pair differing on both sides, the cumulative survivor counts cannot
agree at any run boundary in $v$, including its endpoints. Agreement would split the common trace into
two pieces, each with two different count vectors on its side of the cut. Each piece would then force a
conflict in that side, and these conflicts would have no common run.

Call a run long here if it has length at least $L=N^{1/4}$.

\textbf{Case of at least nine long runs.} Suppose first that $v$ contains at least nine long
runs. Remove vectors with a conflict and with a fully deleted run adjacent to a long run outside the
following exception. The deleted run itself may be one of the two runs of the conflict. More precisely,
remove the vector if there is any conflict and any fully deleted neighbor of a long run which is distinct
from both endpoints of that conflict. The probability is at most $2n\varpi^2(2n/L)\varpi$ by the witness count.

Consequently each remaining vector can have at most four long runs with a fully deleted neighbor. Two
such vectors leave some common long run in $v$ with both neighbors surviving in both embeddings. Its
two output intervals overlap, since $L>2K$, and both are maximal runs of the common trace. Their ends
coincide. This contradicts the condition on cumulative counts.

\textbf{Case of at most eight long runs.} Now suppose $v$ has at most eight long runs. The short runs in $v$ account for at least $.09N$ letters. Partition
$v$ into blocks of length $b=\lfloor\sqrt{N}\rfloor$, ignoring a final partial block. A short-run position is good if its
distance from either end of the block exceeds $L+K$ and deleting this position alone leaves a block with
no period $1\le h\le K$. There are at most
\[
  O\bigl((N/b)(L+K+KL)+b\bigr)=o(N)
\]
exceptions among short-run positions. For a fixed block and $h$, two interior deletions each leaving period
$h$ yield the same word because the first $h$ letters agree. The two sites must then lie in the same run. If
that run is short there are at most $L$ such sites.

The same preliminary set $T$ is used for every embedding in a table. Discard tables where
fewer than five good positions belong to $T$. To see the cost, fix a witness pair for a
conflict and condition on deletion of both its sites. At least $.08N$ good positions
remain for large $N$. Their membership indicators in $T$ are independent with parameter
$\varpi/2$. Since $\delta N\ge s/2$, the mean is at least $cs$ and the probability of fewer
than five successes is at most $e^{-c's}$. A union bound over witnesses gives cost in
probability at most $2n\varpi^2e^{-c's}$.

For each individual embedding choose one conflict witness. Remove its unit weight
if any pair of deletions lies in the same block without being exactly that witness.
The probability is at most
\[
  2n\varpi^2(4b\varpi+2nb\varpi^2).
\]
The two terms count pairs sharing one or zero sites with a possible witness. This step reduces integer
weights in the count table. We still evaluate the mutual information of the two outer count vectors.

Take two remaining embeddings as in the contradiction argument. Among the five common good
deletions at least one lies outside both chosen witnesses. Its block has only this deletion in either
embedding. The two copies of the block with that site deleted occur in the common trace at starting
offsets differing by at most $K$. A nonzero difference would be a forbidden period. Equality would give
identical cumulative counts at the end of the short run containing the site, since that end lies inside the
block. Both are impossible.

\textbf{Conclusion.} The residual mutual information vanishes in both cases.
Indeed $s^2Zn\varpi^2=O(Ns^4(\ln s)^2)$. Relative to this factor, two disjoint witnesses
cost $O(n\varpi^2)$, the additional neighbor in the long-run case costs $O(n\varpi/L)$,
and the two short-run exclusions cost $O(e^{-c's}+b\varpi+nb\varpi^2)$.
Each saves a fixed positive power of $N$ up to logarithms. Hence the total is $O(N^{1-c})$
for some $c>0$, sufficient for every fixed $D$. This proves the first line of~\eqref{eq:4.1}
when all runs have length below $N/100$.

\subsection{A specified run of length \texorpdfstring{$g\ge N/100$}{g >= N/100}}\label{sec:4.3}

Call this the main run. It survives when $a\le K$. Write $l=n-g$. Call a vector exceptional if a conflict
does not involve the main run, or if both its neighbors are deleted entirely. (Here ``a conflict'' means some conflict of the vector, and ``its neighbors'' are the two runs adjacent to the
main run.) The condition depends only
on the deletions outside the main run and is witnessed by a pair of sites there. Its probability is at most
$(2l+1)\varpi^2$.

Among the vectors for a trace with multiple count vectors there is at most one nonexceptional vector.
Indeed, it must have a conflict on just one side of the main run. If that neighbor is on the left, the vector
must be the left greedy count vector. A first discrepancy from the left would require a run with a deletion
followed by a completely deleted one. Its only conflict has the opposite orientation. Here the greedy
embedding can be taken in the original word, ignoring $T$ and the survival constraint. A conflict with
the right neighbor forces the right greedy one. If both types occurred, the first discrepancy of the right
greedy vector from the left greedy one would have to be at the main run. Hence the right greedy vector
would already have deleted the left neighbor, a contradiction. Removing all exceptional counts therefore
leaves entropy zero. This argument also applies to subcollections of the count vectors.

If $\delta N<s/2$ (recall $\delta=\abs{q}$), the bound $Z=O(N)$ gives the second line of \eqref{eq:4.1} at once from $Cs^2Z(2l+1)\varpi^2$ and the
earlier tail. Otherwise $\mu=g\varpi$ is comparable to $s$. Put $h=\sqrt{s}\ln s$ and let $a_c$ be the number of main-run
deletions in the vector $c$.

\textbf{Restriction to typical counts.}
Restrict to $\abs{a_c-\mu}\le h$. For the exceptional vectors the atypical mass is bounded by
$C(2l+1)\varpi^2e^{-c'\ln^2s}$. Indeed the outside witness and main-run deletion count are
independent, and the latter is binomial with mean $\mu\asymp s$.

For an atypical nonexceptional vector in a table with multiple counts, a neighbor must be
deleted entirely. The probability is at most $C\varpi e^{-c'\ln^2s}$. For $l\ge N/s^3$
this suffices, since $s^2 Z\varpi/(l+1)$ is at most a fixed power of $s$.
For $l<N/s^3$ and at least two outside deletions the bound improves to
$Cl\varpi^2e^{-c'\ln^2s}$ by specifying a second site.

Suppose instead $l<N/s^3$ and the atypical nonexceptional vector has exactly one outside
deletion. Its removal costs at most the table's full entropy numerator by monotonicity of
$\cH$. Removing all exceptional vectors leaves zero entropy, so the numerator is at most
$Cs^2$ times the exceptional mass. Each such vector has the same total number of deletions.
If its main count lies within $h/2$ of $\mu$, it must have at least $h/2$ outside deletions
by the triangle inequality. Otherwise we already have a main-run tail bound with threshold
$h/2$. In the former case at least $h/2-2$ outside deletions are needed beyond a fixed
witness pair. Conditional on the witness, the remaining outside mean is at most
$l\varpi=O(s^{-2})$, giving a tail bounded by $e^{-c'\ln^2s}$.
Multiplication by $Cs^2Z$ and summation over the witness choices therefore cost
$O_D((l+1)s^{-D})$ in all cases. This uses $Z\varpi^2=O(s^2(\ln s)^2)$.

\textbf{Cancellation inside the main run.} Fix the trace and the preliminary set outside the main run. Keep
the typical counts just specified. Let $B_c>0$ denote the number of compatible outside embeddings. When
$t$ sites of the main run belong to $T$, define
\[
  M_c(t)=B_c\binom{g-t}{a_c-t},\qquad \Lambda_c(t)=\ln\frac{\sum_b M_b(t)}{M_c(t)}\quad(0\le t\le a_c).
\]
A zero weight contributes zero. The alternating sum over the main-run portion of $T$, before the common
outside sign and $q^a$, is
\begin{equation}\tag{4.5}\label{eq:4.5}
  \sum_c B_c\binom{g}{a_c}\sum_{t=0}^{a_c}(-1)^t\binom{a_c}{t}\Lambda_c(t).
\end{equation}
This uses $\binom{g}{t}\binom{g-t}{a_c-t}=\binom{g}{a_c}\binom{a_c}{t}$.

Fix a positive integer $k$ independently of $N$. By Vandermonde's identity, write $t=u+v$
with factors $\binom{a_c-k}{u}\binom{k}{v}$. The typical range implies $a_c>k$ for large $N$.
Discarding $\abs{u-\mu/2}>2h$ removes, in absolute value, at most the unsigned entropy
sum over $\abs{t-\mu/2}>2h-k$. In fact, for each $c,t$ the discarded binomial weights
are nonnegative and sum to at most $\binom{a_c}{t}$. The event for $t$ is common to the
entire table, so its entropy can again be charged to exceptional entries.
For a fixed exceptional embedding the main-run portion of $T$ has size $\Bin(a_c,1/2)$.
Its mean is within $h/2$ of $\mu/2$ and the cost has the same tail saving as above.

For retained $u$ and every remaining index $b$,
$a_b-u-k\ge\mu/2-3h-k>0$ for large $N$. Thus the list of positive weights is unchanged
at all integers from $u$ through $u+k$. If $a_b\ge a_c$ the ratio $M_b(t)/M_c(t)$ is
\[
  \frac{B_b}{B_c}\frac{(g-a_c)!}{(g-a_b)!}
  \prod_{i=a_c+1}^{a_b}(i-t)^{-1}.
\]
For $a_b<a_c$ invert the swapped expression. Use these ratios to interpolate on the disk
$\abs{\zeta-u}\le s^{1/4}$. There are at most $2h$ factors, each with $i-u\ge c's$.
The ratio divided by its value at $u$ is therefore $1+O(hs^{-3/4})$, uniformly in both indices.
All ratios lie in a common sector about the positive real axis. Their sum has positive
real part and includes $1$, so the principal logarithm gives a single analytic
$\Lambda_c$ agreeing at every required integer. Its modulus is $O(s^2)$ because at $u$
all nonzero counts are integers and their total is at most $e^{Cs^2}$.
For the possible single nonexceptional vector $c_0$ we have the stronger estimate
\[
  \abs{\Lambda_{c_0}(\zeta)}\le C\sum_{b\text{ exceptional}}M_b(u)/M_{c_0}(u).
\]
Indeed, the sum inside this logarithm is one plus a number with nonnegative real part, and we can
integrate the derivative of the logarithm on the straight segment from one.

Up to sign, summation against $(-1)^v\binom{k}{v}$ is a $k$th forward difference.
Iterating the fundamental theorem of calculus expresses it as the integral of
$\Lambda_c^{(k)}(u+x_1+\cdots+x_k)$ over $[0,1]^k$. Each evaluation point has distance
at least $s^{1/4}/2$ from the circle for large $N$. Cauchy's estimate therefore gains a
factor $C_k s^{-k/4}$ over the respective bounds. By
\[
  B_c\binom{g}{a_c}\binom{a_c-k}{u}\le\binom{g}{u}M_c(u),
\]
the multiplier $M_{c_0}(u)$ cancels the denominator in the improved bound.
The factor $\binom{g}{u}$ simply restores the choices of the preliminary sites.
We can now enlarge the unsigned sum to all exceptional embeddings and all assignments
of their deleted sites to $T$, costing at most $Z(2l+1)\varpi^2$ before the entropy and
difference factors. The retained contribution to~\eqref{eq:4.2} is bounded by
\[
  C_ks^{2-k/4}Z(2l+1)\varpi^2.
\]
Since $Z\varpi^2=O(s^2(\ln s)^2)$, choosing $k>4(D+7)$ proves the second line of \eqref{eq:4.1}, and hence also the
first line.

\subsection{One run with at most \texorpdfstring{$3s^5$}{3s\textasciicircum 5} outside letters}\label{sec:4.4}

Here we need a bound of order $N^{-1}$ up to logarithms. For $g\le N/s$ use \eqref{eq:4.4}. Otherwise the main run
survives when $a\le K$. Removing vectors with at least three outside deletions costs at most
\[
  Cs^2N^2(\ln s)^2(l\varpi)^3=O(s^{22}/N).
\]
Restrict to the remaining tables with more than one count vector. A vector with no outside deletions
cannot be present by the conflict criterion. A vector with one outside deletion must be nonexceptional,
so there is at most one. For each trace and fixed preliminary set outside the main run, put $m=a-1\ge
1$. The two groups with one and two outside deletions have respective weights
\[
  U_t=B_1\binom{g-t}{m-t},\qquad V_t=B_2\binom{g-t}{m-1-t}
\]
where $B_1,B_2$ count outside embeddings.

There is no internal count entropy in the first group. The second group's internal entropy numerator
has a common factor $\binom{g-t}{m-1-t}$. Summing with weights $(-1)^t\binom{g}{t}$ kills that factor unless $m=1$. The
survivor is at most $CsB_2$, since $B_2\le\binom{l}{2}$.

If both groups are present, their between-group entropy numerator is $U_tF(b(m-t))$ for $0\le t\le m$,
where
\begin{align*}
  b&=B_2/(B_1(g-m+1)),\\
  F(z)&=(1+z)\ln(1+z)-z\ln z\\
      &=\int_0^\infty(1-e^{-zv})(1-e^{-v})\,\frac{dv}{v^2}.
\end{align*}
The integral identity follows by differentiation for $z>0$ and continuity at zero. In the alternating sum
the factor involving $m-t$ becomes, up to sign, $(1-e^{-bv})^m$. As this is at most $1-e^{-bv}$, the sum is
bounded in modulus by
\[
  B_1\binom{g}{m}F(b)\le Cs\,B_2\binom{g}{m-1}/m.
\]
Here $F(b)\le b(1+\ln(1+1/b))$ and $B_1\le l$. The same bound with the factor $1/m$
dropped covers the internal term at $m=1$. To sum it, fix two outside deletions and
$j=m-1$ main-run deletions. The remaining sites determine one trace. Each of the two
outside deletions can independently belong to $T$, while the main-run assignments have
already been summed with signs. Consequently the sum of the $B_2$ over traces and
outside sets is at most $4\binom{l}{2}$ for each $j$. Restoring
$\binom gj\delta^{j+2}$ and extending the sum to $0\le j\le g$ gives
\[
  Cs\binom{l}{2}(2\delta)^2(1+\delta)^g=O(s^{15}/N).
\]
Together with the removed mass this proves the third line of \eqref{eq:4.1}, completing the proof of Lemma~\ref{lem:4.1}.\qed

\section{A growing run cutoff and its analytic pressure}\label{sec:5}

This section sets up the transfer matrix whose pressures are compared for successive run cutoffs in
Section~\ref{sec:6}. Section~\ref{sec:5.1} computes the weight $A_N$ of a pure run on the disk \eqref{eq:3.1}, see
\eqref{eq:5.2}, and bounds the pure-run weights of a word, \eqref{eq:5.3}. Section~\ref{sec:5.2} introduces the
cutoffs for the mixed interactions and the matrix $K$ of \eqref{eq:5.4}, in which new runs longer than $N$ are
forbidden. Section~\ref{sec:5.3} proves Lemma~\ref{lem:5.1}: the pressure of $K$ has an analytic branch near the
disk, it agrees with the short pressure $P^{(r)}$ of Section~\ref{sec:3} up to an error that is exponentially small in $r$, and the
eigenfunctions have nearly uniform signed marginals on short windows. The proof uses \eqref{eq:2.5},
\eqref{eq:2.6}, \eqref{eq:4.2} and the first line of \eqref{eq:4.1}.

\subsection{The weight of a pure run}\label{sec:5.1}

Write $D_tF(k)=\E F(\Bin\,(k,t))$ with polynomial continuation, and take $F(k)=\ln(k!)$. The mask
entropy for $0^k$ is the expectation of the logarithm of the number of ways to place the survivors. Thus
\[
  G(0^k)=F(k)-D_pF(k)-D_dF(k),\qquad A_k=D_{1+q}F(k)-F(k)-D_qF(k).
\]
The second identity uses $D_tD_u=D_{tu}$. Define $w(v)=(1-v)/(-\ln v)$. The forward difference $\Delta F(i)=
F(i+1)-F(i)$ satisfies $\Delta^2F(i)=\int_0^1v^iw(v)\,dv$. As $F(0)=F(1)=0$, summation twice gives
\begin{equation}\tag{5.1}\label{eq:5.1}
  D_tF(k)=\int_0^1\frac{w(v)}{(1-v)^2}\bigl[(1-t(1-v))^k-1+kt(1-v)\bigr]\,dv.
\end{equation}
Expansion at $t=1$ gives $D_{1+q}F(k)-F(k)=qk\ln k+O(k\delta^2)$. The first derivative at one is $k(F(k)-
F(k-1))$. For $k\ge 2$ the second derivative on the segment is bounded by
\[
  k(k-1)\int_0^1(v+\delta(1-v))^{k-2}\,dv=O(k).
\]
Introduce the entire functions
\begin{align*}
  \Phi(x)&=-\int_0^1\frac{w(v)}{(1-v)^2}\bigl(e^{x(1-v)}-1-x(1-v)\bigr)\,dv,\\
  \Psi(x)&=-\Phi''(x)=\int_0^1w(v)e^{x(1-v)}\,dv.
\end{align*}
Put $x=-Nq$ and expand $(1+x(1-v)/N)^N$ in \eqref{eq:5.1}. On \eqref{eq:3.1} this gives
\begin{equation}\tag{5.2}\label{eq:5.2}
  A_N=-x\ln N+\Phi(x)+\frac{x^2}{2N}\Psi(x)+O(s^6/N).
\end{equation}
In detail, for $z=x(1-v)$ the expansion is $e^z(1-z^2/(2N))$ with absolute error at most $Ce^{\abs{z}}(\abs{z}^3+
\abs{z}^4)/N^2$. The apparent pole at $v=1$ is canceled. Use $e^{\abs{x}}\le C_BN\ln s$ and include the $O(N\delta^2)$ term.

For $u=k\delta\le 1$, \eqref{eq:5.1} gives $\abs{D_qF(k)}\le Cu^2$. For $u\ge 1$ it gives
\[
  \abs{D_qF(k)}\le Ce^u/(u\ln(e+u)).
\]
Indeed, on $v\ge 1/2$ use $Cu^2e^{u/2}$ after cancellation at one. On $v<1/2$ use $\int_0^{1/2}w(v)e^{-uv}\,dv\le
C/(u\ln(e+u))$, splitting at $u^{-1/2}$ for large $u$. Consequently on any word of length at most $4N$,
\begin{equation}\tag{5.3}\label{eq:5.3}
  \sum_I\abs{A_{\min(\abs{I},N)}}\le C_BN/s.
\end{equation}
Fewer than twelve runs can exceed $N/3$ in length. Each capped length gives a contribution
$O_B(N/s)$ since $N\delta\le s+\ln\ln s+B$. For the shorter runs sum the linear terms using
$\sum k\le4N$, the small-$u$ remainders using $u^2\le u$, and the others using the fact that
at most $4N\delta$ runs have $u>1$. Their total is $O(s^2+se^{N\delta/3})$.

\subsection{Two distinct cutoffs}\label{sec:5.2}

Take $\chi(x)=1-10x^3+15x^4-6x^5$ on $[0,1]$, extended by $1$ to the left and $0$ to
the right. Its derivative on the middle interval is $-30x^2(1-x)^2$. Thus $\chi$ is $C^2$
and takes values in $[0,1]$. Fix $A_0>0$, to be taken large later. Put
\[
  U_{N,l}=\chi\bigl((l-N)s/N-A_0\bigr),\qquad m=\lceil N+(A_0+1)N/s\rceil+2.
\]
We use either $U_l=U_{N,l}$ or $U_l=U_{N-1,l}$, with $\ln(N-1)$ replacing $s$ in the second choice. Let $\psi^*$ be
the second endpoint difference of $A_*$. It is zero on pure words and equals $\psi$ on mixed words, because
no run in a mixed word contains both endpoints. Define
\[
  B_0(w)=\sum_I A_{\min(\abs{I},N)}+\sum_{i<j}U_{j-i+1}\psi^*(w_i^j).
\]
For $\abs{w}\le 4N$ the second sum is $O_D(N/s^D)$ for each fixed $D$. To check this, sum the endpoint differences
by parts. The coefficient of $A_*$ on an internal interval of length $l$ is $U_l-2U_{l+1}+U_{l+2}$, at an interval
touching just one boundary it is $U_l-U_{l+1}$, and for the full word it is its own cutoff. The total absolute
coefficient is bounded by
\[
  1+2\sum_l\abs{\Delta U_l}+4N\sum_l\abs{\Delta^2U_l}=O(s).
\]
Indeed the nonzero differences occupy $O(N/s)$ indices, and their sizes are
$O(s/N)$ and $O((s/N)^2)$, respectively. All contributing lengths are at most $m$.
Apply~\eqref{eq:4.1} with one extra power of $s$ and, for example, $K_0=A_0+2$.
In particular $\abs{B_0(w)}\le D_BN/s$ where $D_B$ depends only on $B$.
For this last estimate the mixed term can be made at most $N/s$ for each fixed $A_0$
by increasing the threshold for $N$. Choose $D_B$ large enough to cover the run sum
in~\eqref{eq:5.3} as well. A common enlarged constant $C_B$ for that estimate,
the word bound and~\eqref{eq:5.6} will be specified below.

On length $m$ histories define a matrix $K$ by appending $b$ with weight
\begin{equation}\tag{5.4}\label{eq:5.4}
  K(x,x_2^mb)=\frac12\exp\{B_0(xb)-B_0(x)\}J_t(x,b),\qquad 0\le t\le 1.
\end{equation}
The factor $J_t$ is zero when the new terminal run exceeds $N$, equals $t$ when its length is exactly $N$, and is
one otherwise. Let $J_t(x,y)$ be the product of these factors on appending $y$ after $x$, and $J_t^0(y)$ the product
when starting empty. These definitions are also meaningful for a starting word containing a previous
forbidden run, since only new terminal runs are tested.

The matrix pressure will be denoted $P=\lambda+\ln\lambda_K$, where $\lambda_K$ is its leading eigenvalue on the real axis,
analytically continued as below. The factor $1/2$ in \eqref{eq:5.4} accounts for the additive $\lambda$. Write $\cP_N$ for $P$ with
$U=U_N$ and $t=1$. Here and below we write $U_N$ for the family $(U_{N,l})_l$ of cutoffs, and $U_{N-1}$ for the family
$(U_{N-1,l})_l$.

\subsection{Spectral estimates}\label{sec:5.3}

In the rest of the proof the density of a left eigenvector is relative to uniform probability on histories. Pair
functions by $\langle f,g\rangle=\Efair fg$ without complex conjugation. Norms use absolute values. For a matrix
acting on functions, its integral kernel relative to this measure is its matrix multiplied by the number
of histories. Define
\[
  a=\sum_{l\ge 2}2^{1-l}\Delta^2[k\ln k]_{k=l-2},\qquad 0\ln 0=0.
\]
This is a fixed real constant distinct in notation from the sequence $a_j$.

In the following lemma $B$ is fixed first. The constant $C_B$ is independent of $A_0$.
After $A_0$ is fixed, the threshold for $N$, the positive constants $c,C$ and constants in
the error terms may depend on $B,A_0$. They are uniform in the cutoff choice, in $t$
and on the stated disk.
\begin{lemma}\label{lem:5.1}
With either cutoff and all $0\le t\le 1$, the pressure has an analytic branch on a neighborhood
of \eqref{eq:3.1}. On that disk,
\begin{equation}\tag{5.5}\label{eq:5.5}
  P=P^{(r)}+O(e^{-cr})=\lambda+aq+O(s^{14}/N^2).
\end{equation}
Normalize the right and left eigenfunctions $v,\ell$ by $\langle 1,v\rangle=\langle\ell,v\rangle=1$. Put
\[
  V(y)=J_t^0(y)e^{B_0(y)},\qquad L(x)=\ell(x),\qquad R_1(y)=\lambda_K^{-m}V(y)v(y).
\]
Then
\begin{equation}\tag{5.6}\label{eq:5.6}
\begin{gathered}
  \norm{\ell}_\infty+\norm{v}_\infty\le e^{C_BN/s},\\
  \norm{\ell}_2+\norm{v}_2+\norm{R_1}_2\le e^{Cs^2}.
\end{gathered}
\end{equation}
Averaging $L$ except for its last $h_0=\lceil s^5\rceil$ letters gives $1+O(s^{12}/N)$ at each fixed suffix. The same holds
for $R_1$ at each fixed prefix of this length. The averages here are taken \textbf{before} absolute values.
\end{lemma}

\begin{proof}
We compare $K^m$ with the short-history operator in mean square, locate the principal
eigenvalue of the latter, and transfer its spectral projection and endpoint estimates to $K$.

Write $T=K^m$. Its integral kernel is
\[
  T(x,y)=J_t(x,y)\exp\{B_0(xy)-B_0(x)\}.
\]
Indeed the $m$ appended symbols specify the final history, and the exponent telescopes because all
increments depend only on the last $m$ letters and the new symbol. Make the same construction from
Section~\ref{sec:3} on histories of length $m$, multiplying the one-step matrix by $1/2$. Denote the resulting $m$-step
operator by $T_r$, and put $V_r=e^{A^{(r)}}$ on length $m$ words.

\textbf{Comparison in mean square.} Between these two operators insert the full interaction \eqref{eq:2.4} with hard
span cutoffs $\lfloor\sqrt{N}\rfloor$ and $\lfloor N/20\rfloor$ and without any forbidden runs. The exponents in the short operator
and at the first intermediate cutoff have absolute value $O(s^2)$ by \eqref{eq:2.5}, since we sum over $m$ possible
right endpoints. At the second intermediate cutoff the bound is $O(s^2(1+2\delta)^{N/20})=O(N^{1/4})$. At the
final cutoff we have $O_B(N/s)$ by \eqref{eq:5.3} and Section~\ref{sec:5.2}.

The successive length scales are $R$, $\lfloor\sqrt{N}\rfloor$ and $\lfloor N/20\rfloor$.
At a comparison of scale $L$, mixed differences involve intervals longer than $L$.
The same is true of the pure terms at the first two comparisons.
For independent fair histories their total expected absolute contribution is at most
$CN^2 e^{-cL}$ by~\eqref{eq:2.6}, since the logarithmic loss there is absorbed for large
$L$ and the coefficient of $\sqrt{\delta_N}$ tends to zero.
At the last comparison, put aside words containing a constant interval longer than
$\lfloor N/20\rfloor$. This event has probability at most $CN2^{-\lfloor N/20\rfloor}$.
On its complement all pure terms coincide and no permission factor changes.

More explicitly, let $u,v$ be the two exponents, bounded by $M=o(L)$ in absolute value
at the corresponding comparison, and let $\mathcal E$ be the event put aside (empty at the
first two comparisons). On $\mathcal E^c$ use
$\abs{e^u-e^v}\le e^M\abs{u-v}$ for one factor and $2e^M$ for the other.
On $\mathcal E$ the squared kernel difference is at most $4e^{2M}$ since the permission
factors have modulus at most one. Thus its mean is at most
\[
  2e^{2M}\Efair[\one_{\mathcal E^c}\abs{u-v}]+4e^{2M}\Pr(\mathcal E)
  \le e^{-c'L}.
\]
This covers exceptional initial histories. Starting with the empty history gives the
same bounds for $V$. Taking square roots and summing the three estimates, with
$r=2R$, gives the following Hilbert--Schmidt bound in the uniform product measure,
\begin{equation}\tag{5.7}\label{eq:5.7}
  \norm{T-T_r}_{\mathrm{HS}}+\norm{V-V_r}_2\le e^{-cr}.
\end{equation}

\textbf{The operator on short histories.} On histories of length $r$ itself, use the short one-step matrix
normalized by $1/2$, and write $\lambda_r$ for its eigenvalue near one. At $q=0$ its $r$th power is the uniform
averaging projection. By \eqref{eq:2.5}, on the larger disk $\abs{q}\le c_1/(r\ln r)$ the kernel of this power is
\[
  1+O\bigl(r\delta\ln(e/\delta)\bigr)
\]
uniformly. For sufficiently small fixed $c_1$ a Neumann series on the circle about one of radius $1/3$ gives a
simple eigenvalue and a rank-one spectral projection close to the averaging projection in operator norm. (For the perturbation theory of isolated eigenvalues and spectral projections of matrices, which is used here
and below, see~\cite[Chapter~Two]{Kat95}.)
Subtracting the principal part leaves an operator of norm below $1/2$.
Let $\xi$ be the eigenvalue of the $r$th power enclosed by that circle.
The corresponding one-dimensional image is invariant under the one-step matrix.
Its eigenvalue on the line is analytic, for instance by taking the trace of the matrix
times the analytic projection. Its $r$th power is $\xi$. The quotient by
$\exp((\operatorname{Log}\xi)/r)$ is continuous, takes values among the $r$th roots of
unity and equals one at the origin. Hence it is identically one. This defines
$\ln\lambda_r=(\operatorname{Log}\xi)/r$ and bounds its modulus by $C/r$ on the larger disk.
On~\eqref{eq:3.1} we obtain
\[
  \ln\lambda_r=q(\ln\lambda_r)'(0)+O(r(\ln r)^2\delta^2)
\]
by Cauchy's estimate.

At zero the derivative is the mean derivative of the added score under fair letters. By \eqref{eq:4.2} the mixed
contribution to the full word function has no linear term, since two deletions are necessary for a conflict.
For a pure run $A_k'(0)=k\ln k$. A pure suffix of length $l$ has probability $2^{1-l}$, giving the constant $a$.
Omitting lengths beyond $r$ changes this sum by $O(e^{-cr})$. Within the shorter lengths the omission of
terms with more than $R$ preliminary survivors costs $O(e^{-cR})$ in the derivative, by \eqref{eq:2.6} on the larger disk
and Cauchy's estimate. This proves the claimed expansion of $P^{(r)}=\lambda+\ln\lambda_r$. On \eqref{eq:3.1}, both normalized
short-history eigenfunctions are $1+O(s^{11}/N)$ pointwise. For the latter assertion the projection estimate
first gives closeness in $L^2$, and the $r$-step kernel estimate applied to the two eigenvector equations then
gives the uniform bound.

\textbf{Lifting and perturbation.} Put $u=\lambda_r^m$, so $\abs{u}^{\pm 1}\le e^{Cs^2}$. Let $D$ extend a function on short histories
to length $m$ by reading its last $r$ letters. Let $E$ send a function of $m$ letters to the function on short
histories obtained by appending $m$ letters with the normalized short transition weights. Then $T_r=DE$,
and $ED$ is the $m$th power of the short-history matrix. We have $\norm{D}=1$, $\norm{E}\le e^{Cs^2}$ in $L^2$. If $\Pi$ is the
short principal projection then
\[
  \norm{ED-u\Pi}\le Ce^{-cm/r}.
\]
Indeed, the residual part of each $r$-step power has norm below $1/2$. For fewer than $r$ remaining steps
the absolute row and column sums per step are at most $e^{O(s^2/N)}$.

By
\[
  (\zeta I-DE)^{-1}=\zeta^{-1}\bigl[I+D(\zeta I-ED)^{-1}E\bigr],
\]
the resolvent of $T_r$ has norm at most $e^{Cs^2}$ when $\abs{\zeta}\ge\abs{u}/2$ and $\abs{\zeta-u}\ge\abs{u}/3$. By \eqref{eq:5.7} and a
Neumann series the contour $\abs{\zeta-u}=\abs{u}/3$ encloses one simple eigenvalue of $T$, and the rest of
the spectrum is inside $\abs{\zeta}<\abs{u}/2$. Integrating the resolvent identity along the contour bounds the
difference of the two principal projections by $O(e^{-c'r})$. The eigenvalues differ by the same bound after
decreasing $c'$ if necessary. To avoid a dimension factor, take the trace of the difference of the two
operators multiplied by their respective principal projections. This difference has rank at most two and
norm $O(e^{-c'r})$.

The local analytic eigenvalues agree wherever their defining contours isolate the same
simple eigenvalue. Using a slightly larger $B$ gives a neighborhood of the closed disk.
Write $\zeta_*$ for the isolated eigenvalue of $T$.
Since $K$ commutes with $T=K^m$, it preserves the principal line and acts there by an
analytic scalar $\lambda_K$ with $\lambda_K^m=\zeta_*$. The spectral gap gives strict
dominance in modulus. At $q=0$ the matrix is nonnegative, so this scalar is positive
by the Perron theorem.

The ratio $\zeta_*/u$ is within $O(e^{-c'r+Cs^2})$ of one. The function
$\lambda_r\exp(m^{-1}\operatorname{Log}(\zeta_*/u))$ has $m$th power $\zeta_*$
and agrees with $\lambda_K$ at zero. The same roots-of-unity argument on the connected
disk identifies the two functions. Since $\ln\lambda_r$ is small, this also fixes the
principal logarithm of $\lambda_K$ and gives
$\ln\lambda_K-\ln\lambda_r=m^{-1}\operatorname{Log}(\zeta_*/u)$.
This proves~\eqref{eq:5.5}.

\textbf{Endpoint marginals.} The lifted short principal projection is $u^{-1}D\Pi E$, whose product on the right
with $D$ is $D\Pi$. Thus the right eigenfunction $v_r$ of $T_r$ is the lifted short right eigenfunction, and the
last $r$ letters under the left eigenfunction have density given by the short left eigenfunction. These
normalizations follow from $\langle 1,v_r\rangle=1$ and the pairing of the eigenfunctions being one. In particular the
principal projection paired with constants tends to one. The estimate on the difference of projections
then implies that the normalized eigenfunctions of $T$ and $T_r$ differ by $O(e^{-c''r})$ in $L^2$. Both norms for
$T$ are at most $e^{Cs^2}$ by the formula for the lifted projection.
The kernel bound $\abs{T(x,y)}\le\exp(2D_B N/s)$, Cauchy--Schwarz in each eigenvector
equation and $\abs{\zeta_*}^{-1}\le e^{Cs^2}$ give a sum of uniform norms bounded by
$2\exp(2D_B N/s+O(s^2))$. Thus $C_B=2D_B+2$ works simultaneously
in~\eqref{eq:5.3}, in Section~\ref{sec:5.2} and in~\eqref{eq:5.6} for all sufficiently large $N$.
Passing to a specified suffix of length $h_0$ costs at most $2^{h_0/2}$ in the $L^2$
error, absorbed by its exponential decay in $r$. This proves the marginal estimate for $L$.

For $R_1$ denote reversal by a bar. Both the word energy and the permission factors starting empty are
invariant under reversal. We have
\[
  V(x)T(x,y)=J_t^0(xy)e^{B_0(xy)}=V(\bar y)T(\bar y,\bar x).
\]
It follows that $R_1(\bar x)$ is a left eigenfunction. Its average is
\[
  \lambda_r^{-m}\,\Efair V_rv_r+O(e^{-cr})=1+O(s^{11}/N),
\]
by \eqref{eq:5.7} and the eigenfunction comparison.

For the last equality first expose the initial $r$ symbols from empty and then sum the rest against the short
right eigenfunction. The initial score and $r\ln\lambda_r$ are both $O(s^{11}/N)$, and the short eigenfunction differs
from one by the same order. Since the average of $L$ is also $1+O(s^{11}/N)$, simplicity implies that $R_1(\bar x)$ is
$L(x)$ times a scalar $1+O(s^{11}/N)$. This proves its norm and marginal claims and completes Lemma~\ref{lem:5.1}.
\end{proof}

\begin{remark}[First-order coefficient]
The first-order coefficient of the expansion can be compared with the literature. The estimates \eqref{eq:3.2}
and \eqref{eq:5.5} imply that the coefficient of $d$ in the expansion of Theorem~\ref{thm:1} is $a_1=a/\lambda-1$.
On the other hand, the theorem of Kanoria and Montanari quoted in Section~\ref{sec:1.1}, together with
$h_2(d)=-d\log_2d+d/\lambda+O(d^2)$, gives $a_1=1/\lambda-A_1$ with $A_1$ as in
\cite{KM13}. Shifting the three absolutely convergent sums in the second difference defining
$a$ gives $a=\sum_{k\ge1}2^{-k-1}k\ln k$, also proved in \path{Elementary.lean}.
The definition of $A_1$ then gives
\[
  a/\lambda-1=0.2885312757793885\ldots=1/\lambda-A_1,
\]
with $a=0.8931418208697924\ldots$. To check the decimals one may stop at $k=100$.
The omitted tail is at most $\sum_{k>100}2^{-k-1}k^2<10^{-25}$.
\end{remark}

\section{The change in pressure from admitting a run of length \texorpdfstring{$N$}{N}}\label{sec:6}

This section proves Proposition~\ref{prop:6.1}, the central estimate of the paper. On the disk \eqref{eq:3.1},
admitting runs of length $N$ changes $p$ times the pressure by an explicit main term, up to a small relative error.
The proof occupies Sections~\ref{sec:6.1}--\ref{sec:6.3}. It uses Lemma~\ref{lem:5.1}, Lemma~\ref{lem:4.1} with the
coarse bound \eqref{eq:4.4}, the bounds \eqref{eq:2.5} and \eqref{eq:2.6}, and the argument of
Section~\ref{sec:2.3}. Section~\ref{sec:6.4} then sums the increments $F_N$ over $N$ and identifies the
coefficients of the expansion of $H$, \eqref{eq:6.7}. That step also uses Lemma~\ref{lem:3.1}.

\begin{proposition}\label{prop:6.1}
For any fixed $B$ we can choose a fixed $A_0$ so that on \eqref{eq:3.1}
\begin{equation}\tag{6.1}\label{eq:6.1}
  F_N(q)\coloneqq p(\cP_N-\cP_{N-1})=\frac12\exp\{A_N-(\lambda+aq)N\}\bigl(1+O(s^{25}/N)\bigr).
\end{equation}
In particular this is a relative estimate throughout the disk, including points where the main term is
much smaller than $2^{-N}$.
\end{proposition}

\textbf{Proof of Proposition~\ref{prop:6.1}: organization.} The passage from $\cP_{N-1}$ to $\cP_N$ is made in two
steps. In Section~\ref{sec:6.1} the permission factor is $t=0$, and only the mixed cutoff is changed from $U_{N-1}$
to $U_N$; the resulting change of the pressure is negligible, by \eqref{eq:6.2}. In Sections~\ref{sec:6.2}
and~\ref{sec:6.3} the cutoff $U_N$ is held fixed and $t$ increases from zero to one; the derivative $\partial_tP$
is given by \eqref{eq:6.3} and is then evaluated up to a small relative error.

\subsection{Moving only the mixed cutoff}\label{sec:6.1}

First set $t=0$ in~\eqref{eq:5.4}. A new terminal run of length at least $N$ is forbidden.
For an allowed extension, capping at $N$ or at $N-1$ gives the same increment. Indeed,
an extension of the last run is then shorter than $N$, and starting a new run leaves the
old capped term unchanged. With $U_{N-1}$ the weights thus use only the shorter history.
Factoring a step through that history and interchanging the two rectangular factors
preserves the nonzero spectrum. Repeating this argument identifies the principal
eigenvalues at the two memory lengths. For large $N$ the radius $\delta_N$ decreases,
so both pressure branches are analytic on a neighborhood of the level-$N$ disk.
They agree on its nonnegative real interval, where the leading eigenvalues are positive
and the logarithms are real. The identity theorem identifies the entire branch with
$\cP_{N-1}$.

Change the mixed cutoff from $U_{N-1}$ to $U_N$, keeping $t=0$. Only intervals of length at least $N+A_0N/s-
O(1)$ change. Write $T_0,T_1$ for the two $m$-step operators in this comparison. By \eqref{eq:2.6} and the uniform
exponent bound of Section~\ref{sec:5.2},
\begin{equation}\tag{6.2}\label{eq:6.2}
  \Efair\abs{T_1(x,y)-T_0(x,y)}\le\exp\{-\lambda(N+A_0N/s)+C_BN/s\}.
\end{equation}
Indeed, the $O(N^2)$ possible intervals and the correction $O(\sqrt{\delta_N}\,N+\ln N)$ in the exponent of \eqref{eq:2.6} cost
$o(N/s)$. In all averages on $(x,y)$ the two histories are independent fair words.

Let $\zeta_i$ be the principal eigenvalues of these $m$-step operators. With the normalizations in Lemma~\ref{lem:5.1},
\[
  (\zeta_1-\zeta_0)\langle\ell_1,v_0\rangle=\langle\ell_1,(T_1-T_0)v_0\rangle.
\]
Both comparisons with $T_r$ use the same short operator, with the value of $r$ in \eqref{eq:3.1} at $N$. The cross pairing
is $1+o(1)$ by comparison with the same short operator. The supremum bounds in \eqref{eq:5.6} change only $C_B$
in \eqref{eq:6.2}. This remains true on taking logarithms and dividing by $m$, since both eigenvalues are relatively
close to the same $u$ of Section~\ref{sec:5.3} with $\abs{u}^{-1}\le e^{Cs^2}$. These constants in the exponent are independent
of fixed $A_0$. As $\abs{A_N}\le C_BN/s$, we may choose $A_0$ so large that the cost in \eqref{eq:6.2} for the pressure is at
most $e^{-N/s}$ times the modulus of the principal term in \eqref{eq:6.1}.

\subsection{Differentiating with respect to the permission factor}\label{sec:6.2}

Now hold $U_N$ fixed and increase $t$ from zero to one. For $e\in\{0,1\}$ and words of length $m$ with $x_m=
y_1=1-e$, define
\[
  D_e(x,y)=B_0(xe^Ny)-B_0(x)-A_N-B_0(y).
\]
Here $e^N$ is a run of $N$ copies of the symbol $e$. All pure-run terms cancel. Differentiation of the simple
eigenvalue (see~\cite[Chapter~Two]{Kat95}) gives
\begin{equation}\tag{6.3}\label{eq:6.3}
\begin{aligned}
  \partial_tP&=\lambda_K^{-N-m}\langle\ell,K^{N-1}(\partial_tK)K^mv\rangle\\
  &=e^{A_N-NP}\sum_{e=0}^{1}\Efair\bigl[L(x)R_1(y)\one_{\{x_m=y_1=1-e\}}e^{D_e(x,y)}\bigr].
\end{aligned}
\end{equation}
For fixed $q$ the leading eigenvalue is simple, so differentiation with the chosen pairing
gives $\partial_t P=\lambda_K^{-1}\langle\ell,(\partial_tK)v\rangle$.
Insert $N-1$ powers on the left and $m$ on the right, using the eigenvector equations.
In the resulting path sum only a transition completing exactly $N$ equal letters has
nonzero derivative. At step $N$ this forces the prefix $e^N$ of appended bits and
$x_m=1-e$. The first $N-1$ permission factors equal one and the derivative of the
next is one. The next letter must switch colors, so $y_1=1-e$ and the remaining product
is $J_t^0(y)$. The exponent telescopes to $A_N+B_0(y)+D_e(x,y)$. Summing over $y$
absorbs $2^{-m}$ into the fair average and leaves $\lambda_K^{-m}V(y)v(y)=R_1(y)$.
The remaining factor $2^{-N}\lambda_K^{-N}$ is $e^{-NP}$. No division by $t$ occurs,
so the formula extends to $t=0$ as well.

For $1\le h\le m$ let $D_e^{(h)}$ retain only the last $h$ letters of $x$ and first $h$ of $y$ in the definition of $D_e$. We claim
\begin{equation}\tag{6.4}\label{eq:6.4}
  \abs{D_e^{(h)}}\le C_D(h+1)s^{-D},\qquad \abs{D_e^{(h_0)}}\le Cs^{24}/N,\qquad h_0=\lceil s^5\rceil.
\end{equation}
\begin{proof}[Proof of {\eqref{eq:6.4}}]
In the summation by parts of Section~\ref{sec:5.2} all surviving intervals have length at most $m$. If $h>N/s$, use
the first line of \eqref{eq:4.1} with two extra powers. If $h\le N/s$, each interval containing at least $N/100$ central
letters has one run with at most $2h$ other letters, so the second line of \eqref{eq:4.1} applies. All shorter central
intersections yield intervals of length at most $N/100+2N/s$, and \eqref{eq:4.4} gives $O(N^{-0.9})$ on each of them.
For $h=h_0$ every interval meeting the central run can instead use the third line of \eqref{eq:4.1}, and the rest use
\eqref{eq:4.4} at length at most $h_0$. This proves \eqref{eq:6.4} after including the $O(s)$ total coefficient.
\end{proof}

\subsection{Short boundary windows suffice}\label{sec:6.3}

Put $k_0=\lceil s^3\rceil$. Call a window of length $h\ge h_0$ bad if two copies of it admit the following matching.
Remove at most $2k_0$ letters from each, allow a starting offset of absolute value at most $2k_0$ between
the survivor lists, and require equality on their overlap. In addition require the original indices of each
matched pair to be strictly ordered in the same direction throughout the overlap. There are $h-O(k_0)$
edges in the associated forest. The choice of deleted indices and offset has at most $e^{O(k_0\ln m)}$ possibilities.
Thus a fair window is bad with probability at most $e^{-ch}$.

Consider a mixed interval $w$ of length $n\le m$ containing a full good window.
We need the bound for complex $q$. First take absolute weights as in Section~\ref{sec:2.2},
putting $\delta=\abs q$. Then $\abs{\psi^*(w)}=\abs{\psi(w)}\le\hat\psi(w)$.
The last expression is $(1+2\delta)^n$ times an average with nonnegative weights.
For its upper bound discard the preliminary endpoint requirement. First thin at
retention $(1+\delta)/(1+2\delta)$. On what remains, generate a trace at retention
$1/(1+\delta)$, and draw two independent masks conditional on that trace.
Words of length below two after the first thinning contribute zero.

For a fixed preliminary word and trace let $u$ be the total variation distance in
Section~\ref{sec:2.3}, with $u=0$ in the zero cases. If each of the three masks deletes
at most $k_0$ positions, no meeting would give exactly a forbidden matching.
Indeed, each copy has lost at most $2k_0$ sites of the window, and the difference
in the lengths of its two surviving prefixes gives an offset of at most $2k_0$.
On the overlap, the corresponding survivors have the same symbol by equality of the
traces. Their indices are strictly ordered by the no-meeting property, and pulling
them back through the common preliminary mask preserves this order.

After averaging over the trace each posterior mask has the ordinary mask law
conditional on the preliminary word. Thus each deletion count is binomial, conditionally
for the last two, with mean at most $C s$. A union bound gives
$\E u\le3(eCs/k_0)^{k_0}\le e^{-c s^3\ln s}$, without any independence assumption on
the two unconditioned posterior draws. Jensen's inequality for $F(u)=u\ln(4e/u)$ gives
\[
  \abs{\psi^*(w)}\le(1+2\delta)^n F(\E u)\le e^{-s^3}
\]
for large $N$, since $(1+2\delta)^n=e^{O(s)}$. On a pure interval $\psi^*$ vanishes.

Every cross-boundary interval removed in going from $D_e$ to $D_e^{(h)}$ contains a full one of the two outer
windows. Consequently when both are good we have
\begin{equation}\tag{6.5}\label{eq:6.5}
  \abs{D_e-D_e^{(h)}}\le CN^2e^{-s^3}.
\end{equation}
Let $G$ denote the event that both $h_0$ windows are good. On $G$ the two bounds
\eqref{eq:6.4}--\eqref{eq:6.5} allow $D_e$ to be replaced by $D_e^{(h_0)}$ in the fair
average of~\eqref{eq:6.3}. By~\eqref{eq:5.6} the absolute error is at most
$CN^2\exp(-s^3+Cs^2)=O(e^{-s^3/2})$.

Write $X',Y'$ for these suffix and prefix windows and
$Z_e=\one_G\one_{\{x_m=y_1=1-e\}}\exp D_e^{(h_0)}$, with value zero off the indicated
event. The fair histories are independent and $Z_e$ depends only on the two windows.
Hence the exact complex average after replacement is
\[
 \Efair[L(x)R_1(y) Z_e]
 =\Efair\bigl[\Efair(L\mid X')\,\Efair(R_1\mid Y')\, Z_e\bigr].
\]
Both conditional factors are $1+O(s^{12}/N)$ by Lemma~\ref{lem:5.1}. The exponential
is $1+O(s^{24}/N)$, the endpoint event has probability $1/4$, and $\Pr(G^c)=O(e^{-c h_0})$.
This gives $1/4+O(s^{24}/N)$ per color. Taking absolute values before the conditional
averages would lose the cancellation in the two complex marginals.

For the other pairs double the window size until both windows are good, capping the size
at $m$. Put every still unsuccessful pair into the final group. Membership in a group
of size $h>h_0$ implies failure at the preceding size, which is at least $h/2$.
Thus its probability is $O(e^{-ch})$ without assuming independence between trials.
On the group, $\abs{D_e}=o(h)$ uniformly by~\eqref{eq:6.4}--\eqref{eq:6.5}, using just
\eqref{eq:6.4} for $h=m$. Cauchy--Schwarz bounds the contribution by
$\norm{L}_2\norm{R_1}_2 e^{o(h)}O(e^{-ch/2})$. Since $h\ge s^5$ and the norms cost
$e^{O(s^2)}$, the sum over these groups is $O(e^{-c'h_0})$.

The sum over colors in \eqref{eq:6.3} is therefore $1/2+O(s^{24}/N)$. By \eqref{eq:5.5} we have $N(P-\lambda-aq)=O(s^{14}/N)$,
uniformly in $t$. Integrating \eqref{eq:6.3} from zero to one, including \eqref{eq:6.2} and $p=1+O(s/N)$, proves \eqref{eq:6.1}. This completes the proof of Proposition~\ref{prop:6.1}.\qed

\subsection{Identifying the coefficients of the actual channel}\label{sec:6.4}

This subsection sums the increments $F_N$ over $N$. It proves the existence and uniqueness of the expansion in
Theorem~\ref{thm:1} and the formula \eqref{eq:6.7} for its coefficients.

Fix a sufficiently large $N_*$ and put $F_{N_*}=p\cP_{N_*}$ to start the telescoping sum. By \eqref{eq:6.1}, for $N>N_*$,
\begin{equation}\tag{6.6}\label{eq:6.6}
  \sup_{\abs{q}\le\delta_N}\abs{F_N(q)}\le e^{-\lambda N+O(N/s)}.
\end{equation}
In particular the Taylor coefficients at each fixed order are absolutely summable in $N$. The disks shrink,
so this assertion alone gives no common neighborhood of analyticity.

For real $q\downarrow 0$, take $M=\lfloor 1/q\rfloor$. By Lemmas \ref{lem:3.1} and \ref{lem:5.1} at $N=M$ the partial sum through $M$ differs
from $\lambda H(q/(1+q))$ by $O(e^{-c(\ln M)^9})$. Throughout $N_*\le N\le M$ one has $q<\delta_N/2$. For every fixed $k$,
Cauchy's estimate bounds the total Taylor remainder through degree $k$ by
\[
  O_k(q^{k+1})\Bigl(1+\sum_{N>N_*}e^{-\lambda N/2}\delta_N^{-k-1}\Bigr).
\]
The tails from $N>M$ in the finitely many extracted coefficients cost $O_k(e^{-cM})$. This proves existence
of the expansion to all orders in $q$, and the analytic change of variable gives it also in $d$. Uniqueness
follows by the first differing coefficient.

Let $c_{j,0}$ and $c_{j,1}$ denote the coefficients of $\lambda H(q/(1+q))$ and $\lambda H(d)$ in their indicated variables,
respectively. Then $c_{j,1}=\lambda a_j$ and
\begin{equation}\tag{6.7}\label{eq:6.7}
  c_{j,\eta}=\sum_{N\ge N_*}[q^j](1+q)^{\eta(j-1)}F_N(q),\qquad \eta\in\{0,1\}.
\end{equation}
For $\eta=1$, the change of variable gives
$d^{-j-1}\,dd=q^{-j-1}(1+q)^{j-1}\,dq$ in the residue.
This substitution applies to each analytic increment or its finite jet.
At $j=0$ the factor $(1+q)^{-1}$ leaves the constant term unchanged.

\section{A conjugate pair and the growth of adjacent coefficients}\label{sec:7}

This section proves Theorem~\ref{thm:1}. By \eqref{eq:6.7} the coefficients are sums over the run lengths $N$ of
Taylor coefficients of the increments $F_N$, and \eqref{eq:5.2} and \eqref{eq:6.1} describe $F_N$ on the disk
\eqref{eq:3.1}. The coefficients are extracted by the saddle-point method; for the general method
see de~Bruijn~\cite[Chapters~5 and~6]{dB81} and Flajolet and Sedgewick~\cite[Chapter~VIII]{FS09}.
Section~\ref{sec:7.1} locates a conjugate pair of saddle points $X,\overline{X}$. Section~\ref{sec:7.2} shows that
these are the only global maxima of $\Re\Phi$ on the circle $\abs{z}=\abs{X}$. Section~\ref{sec:7.3} extracts the
coefficient of one increment. Section~\ref{sec:7.4} sums over $N$ and bounds the remaining ranges of $N$. Section~\ref{sec:7.5}
compares adjacent orders and completes the proof.

Allow $j$ to be a sufficiently large real number in the definition of the envelope. Set $S=\ln j$ and $N_0=
j/\lambda$. We write $X=X(j)$ for the solution
\begin{equation}\tag{7.1}\label{eq:7.1}
  X\Phi'(X)=j,\qquad X=S+\ln\ln S+i\pi+o(1).
\end{equation}
Existence and uniqueness in this range will follow below. Write $R=\abs{X}$, $B_j=j+X^2\Phi''(X)$, and
choose the square root with positive real part. (From here on the letter $R$ denotes $\abs{X}$; the cutoff $R$ of \eqref{eq:3.1} does not occur again.) Define
\begin{equation}\tag{7.2}\label{eq:7.2}
\begin{aligned}
  W_N(z)&=z(a-\ln N-\eta j/N)+\frac{z^2}{2N}\Psi(z),\\
  E_\eta(j)e^{i\Theta_\eta(j)}&=\frac{\sqrt{j}}{\lambda^2}\Bigl(\frac{j}{e\lambda}\Bigr)^{j}\frac{\exp\{\Phi(X)+W_{N_0}(X)\}}{X^j\sqrt{B_j}}.
\end{aligned}
\end{equation}
Take the principal logarithm in $X^j$, a positive amplitude $E_\eta$ and a continuous phase. The $E,\Theta$ of
Theorem~\ref{thm:1} correspond to $\eta=1$.

\subsection{Locating the pair}\label{sec:7.1}

For $\Re z=u\ge\abs{z}/2$, $u\ge 1$ and $0\le k\le 4$,
\begin{align*}
  \Phi^{(k)}(z)&=-e^zL_k(z)+O(\abs{z}^2e^{u/2}),\\
  L_k(z)&=\int_0^{1/2}\frac{(1-v)^{k-1}e^{-zv}}{-\ln v}\,dv.
\end{align*}
This follows by splitting the defining integral at $1/2$ and using the exponential remainder at the upper
endpoint for $k=0,1$. Substituting $v=w/u$ gives, as $u\to\infty$,
\[
  L_k(u)\sim\frac{1}{u\ln u},\qquad \abs{L_k^{(b)}(u+iy)}\le C_bL_k(u)u^{-b}\quad(b\ge 0,\ y\in\R).
\]
Indeed on $w\le\sqrt{u}$ one has $\ln u/\ln(u/w)\le 2$, and the rest has an exponential tail even with a fixed
factor $w^b$.

Set $z_*=S+\ln\ln S+i\pi$. Uniformly for $\abs{z-z_*}\le 1/2$,
\[
  z\Phi'(z)/j=e^{z-z_*}(1+o(1)).
\]
Rouch\'e's theorem applied after subtracting one proves \eqref{eq:7.1} with a single simple root in this disk. Using
$zL_1(z)/(uL_1(u))=1+O(1/u)$ there and taking arguments gives
\begin{equation}\tag{7.3}\label{eq:7.3}
  \Im X=\pi+O(1/S),\qquad B_j\sim jX,\qquad X'(j)=X/B_j.
\end{equation}
The second assertion follows by taking the ratio of the first two derivatives of $\Phi$ at $X$. The last is implicit
differentiation, valid because the local choices of the simple root agree.

\subsection{Excluding all other arcs}\label{sec:7.2}

The only global maxima of $\Re\Phi$ on $\abs{z}=R$ are $X$ and $\overline{X}$. To verify this, write $T=e^RL_0(R)\sim j/R$.
Expanding $L_0$ at $R$ gives
\[
  \Re\Phi(X)=T\Bigl(1-\frac{\pi^2}{2R}+O(R^{-2})\Bigr).
\]
Indeed $\Re X=R-\pi^2/(2R)+O(R^{-2})$, and the linear imaginary change in $L_0$ contributes only relative
$O(R^{-2})$ to the real part after multiplication by $-e^{i\Im X}$.

For $\Re z<R/2$ use $\abs{\Phi(z)}\le CR^2e^{R/2}$ directly. When $u=\Re z\ge R/2$ and $\abs{\Im z}\ge 2\pi$, the function
$e^uL_0(u)$ is increasing. As $u\le\sqrt{R^2-4\pi^2}$, we have
\[
  \abs{\Phi(z)}\le T(1-2\pi^2/R+O(R^{-2})).
\]
The loss relative to $\Re\Phi(X)$ is at least $cj/R^2$ in absolute units. Elsewhere $\Re\Phi(z)=T(-\cos(\Im z)+
O(1/R))$, so only fixed small neighborhoods of imaginary parts $\pi$ and $-\pi$ remain. In them the angular
second derivative
\[
  -\Re\bigl(z\Phi'(z)+z^2\Phi''(z)\bigr)
\]
is at most $-cjR$, by the integral estimates above with these neighborhoods chosen small. The angular
derivative vanishes at $X,\overline{X}$ by \eqref{eq:7.1}. Therefore, at angular distance at least
\[
  \rho=S^2/\sqrt{jR}
\]
from both points, $\Re\Phi$ loses at least $cS^4$.

\subsection{Extracting a coefficient}\label{sec:7.3}

Return to integer $j$. Fix $B=10$ in \eqref{eq:3.1}, and choose $A_0$ accordingly in Proposition~\ref{prop:6.1}. For $j/10\le N\le
10j$, the circle $\abs{z}=R$ lies inside $\abs{z}\le N\delta_N$. Equations \eqref{eq:5.2} and \eqref{eq:6.1} give uniformly on this circle
\begin{equation}\tag{7.4}\label{eq:7.4}
  (1-z/N)^{\eta(j-1)}F_N(-z/N)=\frac12e^{-\lambda N+\Phi(z)+W_N(z)}\bigl(1+O(S^{25}/j)\bigr).
\end{equation}
In the change-of-variable factor the error in using just $-\eta jz/N$ in its logarithm is $O(S^2/j)$. The function
$\Psi$ and its first two derivatives are bounded by $\Psi(R)=O(j/R)$ on the circle. Hence $W_N$ and its first two
angular derivatives are respectively $O(S^2),O(S^3),O(S^4)$.
To compare the discarded arcs with the modulus of one saddle contribution, use
$\Re\Phi(z)\le\Re\Phi(X)-cS^4$ there and
$\Re(W_N(z)-W_N(X))\le CS^2$. The full angular measure is at most $2\pi$, while
the central Gaussian has width of order $(jR)^{-1/2}$. The relative cost is at most
$C\sqrt{jR}\exp(-cS^4+CS^2)=o(j^{-2})$ for large $j$. This comparison does not divide
by the real part of a saddle contribution.

On the arc $z=Xe^{i\theta}$, $\abs{\theta}\le\rho$,
\begin{align*}
  \Phi(z)+W_N(z)-ij\theta={}&\Phi(X)+W_N(X)-B_j\theta^2/2\\
  &+b_1\theta+b_3\theta^3+O(jR^3\theta^4+S^4\theta^2),
\end{align*}
with $\abs{b_1}\le CS^3$, $\abs{b_3}\le CjR^2$. The linear contribution of $\Phi$ canceled because of \eqref{eq:7.1}. On this arc the
squared magnitude of the odd correction and the magnitude of the remainder are both $O(S^{14}/j)$.

Expand the exponential of the correction through the odd terms, which integrate to zero by symmetry.
Since $\Re B_j\sim jR$, the Gaussian integral can be extended to the full line with an exponentially small
relative error. The integral of the absolute Gaussian is comparable to the modulus of its complex integral.
This justifies using the uniform relative error in \eqref{eq:7.4} even for a complex central value. Adding the
conjugate arc cancels the prefactor $1/2$ in \eqref{eq:7.4}. Cauchy's formula now gives the $N$th summand of \eqref{eq:6.7} as
\begin{equation}\tag{7.5}\label{eq:7.5}
  \frac{(-1)^jN^je^{-\lambda N}}{\sqrt{2\pi}}\bigl(\Re G_N+O(S^{25}/j)\abs{G_N}\bigr),\qquad
  G_N=\frac{\exp\{\Phi(X)+W_N(X)\}}{X^j\sqrt{B_j}}.
\end{equation}
Here $(-N)^j$ comes from $q=-z/N$. The error in \eqref{eq:7.5} is measured relative to $\abs{G_N}$, which is important
near a zero of $\Re G_N$.

\subsection{Summing over run lengths}\label{sec:7.4}

Keep $\abs{N-N_0}\le\sqrt{j}\,S^2$ and let $u=\lambda(N-N_0)/\sqrt{j}$. Taylor expansion gives
\begin{equation}\tag{7.6}\label{eq:7.6}
  \frac{N^je^{-\lambda N}G_N}{(j/(e\lambda))^jG_{N_0}}=e^{-u^2/2}\Bigl(1+cu+\frac{u^3}{3\sqrt{j}}+O(S^{13}/j)\Bigr),
\end{equation}
where $c$ depends on $j,\eta$ with $\abs{c}\le CS/\sqrt{j}$. Indeed the first two derivatives of $W_N(X)$ with respect to
real $N$ are $O(S/j)$ and $O(S/j^2)$ in this window. The cubic comes from the logarithm of $N^je^{-\lambda N}$.

The trapezoidal sum on the line with spacing $\lambda/\sqrt{j}$, multiplied by that spacing, differs from the integral
by $O(1/j)$ for the Gaussian and its products with the two odd monomials, uniformly in the grid shift.
This follows by bounding the error on each subinterval by the squared spacing times the integral of the
absolute second derivative there. Truncation at the endpoints of the window costs $O(e^{-cS^4})$. Outside
this window but inside $[j/10,10j]$, $N^je^{-\lambda N}$ loses at least the factor $e^{-cS^4}$, by strict concavity of its
logarithm with second derivative $-j/N^2$. This dominates $\abs{G_N/G_{N_0}}\le e^{O(S^2)}$. Thus the central range
in \eqref{eq:6.7} contributes
\begin{equation}\tag{7.7}\label{eq:7.7}
  \lambda(-1)^jE_\eta(j)\bigl(\cos\Theta_\eta(j)+O(S^{26}/j)\bigr).
\end{equation}
In particular the factors $1/\sqrt{2\pi}$ and $\sqrt{2\pi j}/\lambda$ from the two Gaussian calculations, followed by division
by $\lambda$ for bits, give $\sqrt{j}/\lambda^2$ in \eqref{eq:7.2}.

The initial term is $O(C^j)$. For the other terms \eqref{eq:6.6} and Cauchy's estimate give
\[
  \delta_N^{-j}\exp\{-\lambda N+CN/s+j\delta_N\}.
\]
For $N\le\sqrt{j}$ this is at most $(C\sqrt{j})^j$. For $N\ge j^2$ it is at most $e^{-\lambda N/2}$ when $j$ is large. In each remaining
tail take $j$th roots and divide by $j/\ln j$.

For $\sqrt{j}\le N\le j/10$ the result is at most $.2+o(1)$ since $\ln j/\ln N\le 2$. For $10j\le N\le j^2$ it is at
most $10e^{-10\lambda}+o(1)$, using $(N/j)e^{-(\lambda-o(1))N/j+o(1)}$. Both are strictly below $1/(e\lambda)$. Equation \eqref{eq:7.2} with
$\Re\Phi(X)\sim j/R$ gives $E_\eta(j)^{1/j}\sim j/(e\lambda\ln j)$, so these tails are exponentially negligible. This proves the
coefficient formula of \eqref{eq:1}.

\subsection{Adjacent orders}\label{sec:7.5}

Take a continuous logarithm of \eqref{eq:7.2}. The derivative of $\Phi(X)-j\ln X$ is precisely $-\ln X$ by \eqref{eq:7.1}.
Equations \eqref{eq:7.2}--\eqref{eq:7.3} and $\Psi(X),\Psi'(X)=O(j/R)$ give $B_j'=O(R)$ and
\begin{equation}\tag{7.8}\label{eq:7.8}
  \bigl(\ln E_\eta(j)+i\Theta_\eta(j)\bigr)'=\ln(j/\lambda)-\ln X+O(S^2/j),\qquad \arg X\sim\pi/S.
\end{equation}
Integrate over the two unit intervals on either side of $j$, using $X'/X=1/B_j$. The amplitude ratios at $j\pm
1$ relative to $j$ are $(j/(\lambda R))^{\pm 1}(1+O(S^2/j))$. The phases there are $\Theta_\eta(j)\mp\arg X+O(S^2/j)$.

By $\cos^2t-\cos(t-u)\cos(t+u)=\sin^2u$ the adjacent determinant divided by $E_\eta(j)^2$ is $\sin^2(\arg X)+
O(S^{30}/j)$, asymptotic to $\pi^2/S^2$. The larger absolute cosine at adjacent orders is at least $\sin((\arg X)/2)-
O(S^2/j)$, which gives the limit in \eqref{eq:2}. Finally \eqref{eq:7.8} makes the phase eventually decreasing with steps
tending to zero and with unbounded total change. Among the even orders, and separately among the
odd orders, subsequences of the cosine approach both $1$ and $-1$. This gives the single-order upper limit
and completes the proof of Theorem~\ref{thm:1}.\qed

\section{Formal differential transcendence}\label{sec:8}

This section proves Theorem~\ref{thm:2}. It uses Theorem~\ref{thm:1} through the coefficient formula in
\eqref{eq:1} and through the properties \eqref{eq:7.2} and \eqref{eq:7.8} of the envelope and the phase for
$\eta=1$. The idea is the following.

An Euler derivative multiplies the coefficient of order $n$ by $n$. On the other hand, shifting that index down
by one changes the envelope by a factor asymptotic to $\lambda\ln n/n$. The remaining logarithm distinguishes
terms with matching powers of $n$. We use this distinction to prove Theorem~\ref{thm:2}.

\subsection{A convolution estimate}\label{sec:8.1}

For each fixed $k\ge 0$, \eqref{eq:7.8} gives
\begin{equation}\tag{8.1}\label{eq:8.1}
  \frac{E(n-k)}{E(n)}\sim\Bigl(\frac{\lambda\ln n}{n}\Bigr)^{k}.
\end{equation}
There is a single sequence of integers $n\to\infty$ along which, for every fixed $k$,
\begin{equation}\tag{8.2}\label{eq:8.2}
  a_{n-k}=(-1)^{n-k}E(n-k)(1+o(1)).
\end{equation}
Indeed $\Theta'(x)\sim-\pi/\ln x$, so the phase decreases without bound and its
derivative tends to zero. Choose the integer $n$ nearest to each successive large real
crossing of a multiple of $2\pi$. For every fixed $k$, the distance from $n-k$ to that
crossing is bounded by $k+1$. The mean value theorem gives the same limiting cosine
$1$ along this single sequence for each $k$.

Fix the integer $m$ of Theorem~\ref{thm:2}. Put $U_j=j^mE(j)$ for $j\ge1$, assigning
positive values to any unspecified early terms. These weights are distinct from the
cutoffs $U_{N,l}$ of Section~\ref{sec:5.2}. For any fixed integer $L\ge1$ we have
\begin{equation}\tag{8.3}\label{eq:8.3}
  \sum_{j=L}^{n-L}U_jU_{n-j}=O_L(U_{n-L}).
\end{equation}
\begin{proof}[Proof of {\eqref{eq:8.3}}]
We have $U_{j+1}/U_j\sim j/(\lambda\ln j)$. For a sufficiently small fixed $\delta>0$ (in this proof $\delta$ is a
small fixed number, not $\abs{q}$) the ratio of successive products on
$L\le j\le\delta n$ is at most $1/2$ for all large $n$. This follows by comparing $j/\ln j$ to $(n-j-1)/\ln(n-j-
1)$ beyond a fixed initial interval, and handling the finite initial ratios separately. The other end follows
by symmetry.

In the middle, $x=j/n\in[\delta,1-\delta]$, the quantity $n^{-1}\ln(U_jU_{n-j}/U_n)$ equals
\[
  x\ln x+(1-x)\ln(1-x)+o(1)
\]
uniformly by \eqref{eq:7.2}. This part is exponentially small relative to $U_n$, and therefore to $U_{n-L}$.
\end{proof}

Give each ordered composition $(j_1,\dots,j_k)$ of $n$ into positive integers weight $\prod_iBU_{j_i}$ for fixed $B>0$.
The total weight $T_n$ satisfies $T_n\le K_BU_n$. Indeed
\[
  T_n=BU_n+\sum_{j=1}^{n-1}BU_jT_{n-j}.
\]
By \eqref{eq:8.3} with $L=1$ the induction step holds once $B\sum U_jU_{n-j}/U_n\le 1/2$. Choose $K_B\ge 2B$ large
enough to cover the earlier terms.

The total weight of compositions with \textbf{every} part at most $n-L$ is $O_{B,L}(U_{n-L})$. To see this take $n>
3L$. If a part lies in $[L,n-L]$, move that part to the front, recording its original position at a cost of at
most the number of parts. Replacing $B$ by $2B$ absorbs this factor. If all parts are shorter than $L$, split
after the shortest initial list of total size at least $L$. In both cases the result consists of two compositions
with totals in $[L,n-L]$. Sum the corresponding products of total weights and use \eqref{eq:8.3}.

\subsection{Extracting a single dominant term}\label{sec:8.2}

Suppose a nonzero analytic $P$ gives a formal identity when evaluated at $d$ and $Y_i=\cD^i(A-a_0)$ for
$0\le i\le m$. We may arrange that at least one series
\[
  Q_i(d)=(\partial_{Y_i}P)(d,Y)
\]
is nonzero. Otherwise take a mixed partial in the $Y_i$ of least order that is nonzero after substitution, and
use as the new relation the partial derivative one step before it. Such a partial exists because translation
by the formal vector $Y(d)$ is an automorphism of the formal series ring, all its entries having zero
constant term.

Write $q_{ik}=[d^k]Q_i$. For fixed $L$ and $n>3L$ the coefficient of order $n$ in the relation is
\begin{equation}\tag{8.4}\label{eq:8.4}
  \sum_{i=0}^{m}\sum_{k=0}^{L-1}q_{ik}(n-k)^ia_{n-k}+O_L(U_{n-L}).
\end{equation}
\begin{proof}[Proof of {\eqref{eq:8.4}}]
In a monomial of $P$ every factor $d$ or $Y_i$ contributes at least one degree. If a factor contributes more
than $n-L$, it is unique and must come from some $Y_i$. Marking it gives exactly the partial derivative
counts in the displayed sum. The absolute coefficient of degree $j$ of each factor is bounded by a constant
times $U_j$. Convergence of $P$ bounds the sum of absolute coefficients of each total degree $k$ by a fixed
exponential in $k$. The last composition estimate therefore bounds the entire remaining contribution,
even when $P$ is an infinite convergent series.
\end{proof}

Among the nonzero $q_{ik}$ choose the lexicographically largest pair $(i-k,k)=(M,k_*)$. This maximum
exists because $i$ is bounded, and it determines $i_*=M+k_*$ uniquely. Fix $L$ with $k_*<L$ and $m-L<
M$. Divide \eqref{eq:8.4} by
\[
  (-1)^nE(n)n^M(\ln n)^{k_*}
\]
and take the subsequence of \eqref{eq:8.2}. By \eqref{eq:8.1} all terms but one tend to zero, including the remainder. The
limit is $(-\lambda)^{k_*}q_{i_*k_*}\ne 0$, contradicting the formal identity. This proves Theorem~\ref{thm:2}.\qed

As a consequence the formal series $A$ is differentially transcendental over the field of convergent
meromorphic germs. Ordinary derivatives and Euler derivatives are related by an invertible triangular
transformation over that field. Clearing poles would turn a polynomial differential equation into a
relation excluded by \eqref{eq:3}. This conclusion concerns formal series. Passing an asymptotic expansion
through arbitrary derivatives of an actual function would require an additional argument.

\section{A restriction on finite formulas}\label{sec:9}

We prove Theorem~\ref{thm:3} using an input independent of formal differential transcendence. In this section
let $\cR=\Ranstarexp$, the real ordered field expanded by restricted convergent generalized power series and
the global exponential~\cite{DS98,DS00}. Ordinary restricted analytic functions are included. Real constants are allowed
as parameters. It is enough to use the smaller $\Ranexp$~\cite{DMM94} for the examples involving finite alphabets below.
Section~\ref{sec:9.1} states the two properties from~\cite{RSS24} that are used, Section~\ref{sec:9.2} proves
Theorem~\ref{thm:3}, and Section~\ref{sec:9.3} discusses which formulas the theorem excludes.

\subsection{The input from transasymptotic expansions}\label{sec:9.1}

Use the order-preserving field embedding $\varphi$ of~\cite{RSS24} for germs at $+\infty$
of one-variable functions definable in $\cR$. Write $y$ for the identity germ and
$Y=\varphi(y)$. We use two facts about its image in the ordered transseries field.
\begin{enumerate}
\item Every initial truncation of an image series is again in the image.
This includes infinite initial segments by Definition~2.8 and the Main Theorem
of~\cite{RSS24}. See Sections~4.3--4.4 there for the construction and proof.
\item An image series supported on nonnegative integral powers of $Y^{-1}$ is a
convergent ordinary power series in $Y^{-1}$. Indeed,
\href{https://arxiv.org/pdf/2402.12073v2\#page=16}{Lemma~5.2(2) and the proof of Corollary~5.3(1)}
of~\cite{RSS24} give a convergent generalized power series for this class.
If only integer exponents occur, its convergence condition
\cite[Definition~3.4]{RSS24} reads $\sum_{j\ge0}|c_j|r^j<\infty$ for some $r>0$,
with missing coefficients set to zero. This is precisely absolute convergence on a
disk of positive radius. For $\Ranexp$ one can instead use Lemma~5.2(1).
\end{enumerate}
In particular it is permissible to keep every monomial at least as large as some negative integer power
of $Y$, excluding those smaller than all such powers. This is an initial segment in descending order of
magnitude.

\subsection{A power-sized error of fixed sign}\label{sec:9.2}

Given $V$ as in Theorem~\ref{thm:3}, put $B(y)=V(1/y)+h_2(1/y)$ for sufficiently large
$y$. This is a definable germ since inversion is definable away from zero and the graph of
the logarithm is obtained by reversing that of the exponential. Let $T$ be the above
truncation of
$\varphi(B)$. If $T=\sum_{j\ge 0}a_jY^{-j}$, property 2 would give this series a positive radius of convergence, in contradiction
with \eqref{eq:2}. Therefore the difference of these two formal series has a leading term $c\fm$ with $c\ne 0$.
All monomials involved have magnitude at least $Y^{-n}$ for some integer $n$ depending on the monomial.
Choose $k\ge 1$ so that $\fm$ strictly dominates $Y^{-k}$. Then
\[
  \varphi(B)-\sum_{j=0}^{k}a_jY^{-j}
\]
still has leading term $c\fm$. Order preservation shows that eventually
\[
  \sgn\,(c)\Bigl(B(y)-\sum_{j=0}^{k}a_jy^{-j}\Bigr)>2y^{-k}.
\]
By the real asymptotic expansion of Theorem~\ref{thm:1} the difference between the polynomial here and $H(1/y)$
is $O_k(y^{-k-1})$. This gives \eqref{eq:4}. To compare $V$ directly with $H$, omit the addition of $h_2(1/y)$. This proves
Theorem~\ref{thm:3}.\qed

\subsection{Which formulas does this exclude?}\label{sec:9.3}

For finite alphabets, probabilities, finite sums and $-x\log_2x$ with value zero at zero define entropy
and mutual information in $\cR$. A nonempty definable family of values with a finite supremum has a
definable supremum as a function of its parameters. Its graph is specified by the upper-bound property
and approximation from below, both first-order conditions. No boundedness of the parameter set or
attainment assumption is needed. The same holds for infima and any finite alternation of these operations.

Consequently the restriction applies, for example, to a proposed single-letter formula involving a fixed
number of auxiliary variables with fixed finite alphabets, algebraic probability constraints, and mutual
information objectives. It also covers finite minimax games with data built using the specified functions,
and finite implicit systems of that kind selecting a unique value. Even an arbitrary choice from finitely
many such candidate formulas has absolute error bounded below by a common power of $d$ for small $d$,
though the sign may then vary.

\textbf{A finite-block consequence.}
Let $C_n(p)$ be the maximum mutual information for $n$ input bits divided by $n\lambda$,
with the mutual information in nats. The transition probabilities are finite sums of mask
probabilities and hence polynomials in $p$. Maximizing over the input simplex is a definable
operation. For every fixed $N\ge1$ there is an integer $k\ge1$ such that, for all sufficiently
small $d>0$, simultaneously for $1\le n\le N$,
\[
  d^k\le C_n(1-d)-C(1-d)\le\frac{\ln(n+1)}{n\lambda}.
\]
Indeed~\eqref{eq:2.1} gives the upper bound and fixes the sign in~\eqref{eq:4}. Take the
largest of the finitely many exponents and the smallest of the thresholds, with $d<1$.
Consequently any choice of block length giving an error $o(d^j)$ for every fixed $j$
must tend to infinity as $d\downarrow0$. This argument imposes no rate of growth on
that block length.

\textbf{Limits of the conclusion.}
A fixed number of real variables alone does not ensure definability. For example, allowing
unrestricted sine makes it possible to quantify over integers by imposing
$\sin(\pi x)=0$. An optimization over arbitrary measures on a compact interval can also
involve infinitely many degrees of freedom.

Even with finite hidden states, the conditional prediction problem can have a continuum
of optimal probabilities. For example, take the stationary two-state process whose
output-labeled transition matrices are
\[
 T_0=\begin{pmatrix}2/5&0\\3/10&3/10\end{pmatrix},
 \qquad
 T_1=\begin{pmatrix}3/10&3/10\\0&2/5\end{pmatrix}.
\]
Rows index the old state and columns the new state. If $x$ is the probability of the
second state, the posterior maps are $3x/(4+2x)$ and $(3+x)/(6-2x)$.
Each has Lipschitz constant at most $3/4$, and the two images are $[0,1/2]$ and $[1/2,1]$.
Their length-$n$ images cover $[0,1]$ with disjoint interiors and tend uniformly to
points as $n$ increases. Every word has positive probability, at most $(3/5)^n$.
Thus the limiting posterior has full support and no atoms, since at most two such
intervals contain any given point. The conditional probability of output $1$ is
$(3-x)/5$. Strict optimality of the true conditional probability under logarithmic loss
forces every optimal predictor to have this atomless law on $[2/5,3/5]$.
The formal details are in \path{Sec93Hidden.lean} through \path{Sec93Prediction.lean}.
This example concerns prediction. It does not rule out a different formula for an
entropy rate. Theorem~\ref{thm:1} also leaves open real analyticity of capacity on
intervals away from the noiseless endpoint.

\clearpage
\phantomsection
\section*{Formalization}\label{sec:formalization}
\addcontentsline{toc}{section}{Formalization}

\small
\setlength{\parskip}{0.39\baselineskip plus 0.6pt minus 0.6pt}
The sources are in \path{anc/lean/}. In its \path{BdcExpansion/} directory,
\path{PaperStatement.lean} imports only Mathlib and states the target.
The theorem in \path{PaperConclusion.lean} has type
\begin{center}
  \texttt{BdcExpansion.paper : BdcExpansion.Paper.Result}
\end{center}
with no further hypotheses. Below we omit \texttt{BdcExpansion} from qualified names. The table in \path{anc/equations.tsv} gives the pages, source lines and
related declarations for all numbered displays. A declaration listed there may provide a definition,
a step of a proof or a consequence. The map is a reading aid.

\subsection*{What the statement quantifies over}

\textbf{The experiment.} The encoder assigns a binary word of length $n$ to each of $M$ messages.
The decoder is a total function on finite lists of bits. For each message,
\texttt{Paper.success} sums over the masks that decode correctly, weighting each mask by the product of
its retention and deletion probabilities. The predicate \texttt{Paper.attainable} uses maximal error
at every sufficiently large block length. The supremum of attainable rates defines $C$. The bridge in
\path{PaperBridge.lean} proves agreement with the internal channel definitions.
The coding theorem \texttt{FixedBlock.coding} identifies this value with the one from block mutual
information, also for the average-error convention.

\textbf{Theorem~\ref{thm:1}.} The witnesses are a common saddle function $X$, two coefficient
sequences and an envelope and phase for each sequence. The predicates \texttt{Paper.Saddle}
and \texttt{Paper.Polar} use the complex derivatives in~\eqref{eq:7.1} and the expression
in~\eqref{eq:7.2}, with the indicated square-root branch. The structure
\texttt{Paper.Asymptotics} includes the one-sided remainder at every order, uniqueness,
phase differentiation in a real variable, the relative cosine estimate, the adjacent
determinant and both limits in~\eqref{eq:2}. It is instantiated for $H$ and for the
composition $q\mapsto H(q/(1+q))$.

\textbf{Theorem~\ref{thm:2}.} The predicate \texttt{Paper.Free} reuses these coefficient
sequences. It quantifies over every $m\ge0$ and every nonzero multivariate series whose
coefficients are absolutely summable with weights $r^{|\alpha|}$ for some $r>0$.
Only the outer series carries a convergence hypothesis. The formal substitution is nonzero
for both coefficient fields $\R$ and $\mathbb C$, in each coordinate $d$ and $q$.

\textbf{Theorem~\ref{thm:3}.} The graph in \texttt{Paper.Defined} is a first-order definable
set in the explicit language of Section~\ref{sec:1.3}. All real parameters are allowed.
For each graph the conclusion \texttt{Paper.Separated} gives a fixed sign, an integer $k\ge1$
and an eventual bound by $d^k$ from below after applying the sign. This assertion is made for
each of $C(1-d)$ and $H(d)$, with possibly different signs and exponents.

\subsection*{Proof routes and scope}

For a broader collection of intermediate statements see \texttt{end\_to\_end} and
\texttt{article}. Some proofs take different routes in Lean. For instance, the coding theorem
works with explicit candidate splits and concentration of finite sums.
The two masks of the $01$ example in Section~\ref{sec:3.1} and the conditional product
identity are treated in \path{Sec34Repair.lean}. In the pressure calculation, bounds on
finite matrix powers give the isolated eigenvalue and control the logarithm.
The constants for Lemma~\ref{lem:5.1} are explicit in
\path{Sec5PaperForm.lean}. The simultaneous bound with one $C_B$ appears in
\path{Sec5Shared.lean}.

Section~\ref{sec:9} cites a general theorem on definable germs. The formal proof builds the
part needed for this particular structure. It handles quantified formulas, represents
one-variable germs by series on ordered scales, constructs an order-preserving embedding
into a Hahn field and proves the required truncation and convergence properties.
In particular, \texttt{rssHypothesis} in \path{GermEmbedding.lean} is a proved theorem.
The implementation with actual germs also gives \texttt{rssExact} in \path{GermExact.lean}.
The proof makes no assumption that the cited results hold, and makes no claim to formalize
their full generality.

\subsection*{Checks and reproduction}

The checks used Lean~4.37.1 on Linux x86-64, Mathlib \texttt{v4.37.1} at revision
\texttt{58f6e1abecd1}, and the locked dependencies in \path{lake-manifest.json}.
There are 330 library modules and an aggregate import. We checked two exports, each with
its dependencies. Counting a group of inductive declarations once gives the middle column.
The last column counts individual types, constructors and recursors within those groups.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Export & Declaration groups & Declarations \\
\midrule
\texttt{BdcExpansion.paper} alone & 84,231 & 86,856\\
All 11,950 project kernel declarations & 89,441 & 92,119\\
\bottomrule
\end{tabular}
\end{center}

Both exports were accepted by Lean in default and paranoid modes, \texttt{lean4lean},
\texttt{nanoda}, \texttt{con-leche} and \texttt{con-ron}. The latter two used
\verb|--verified|. The two Lean modes share a kernel.
The only reported axioms were \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. In a separate negative control all six checks rejected a copy of the
full export in which the proof of \texttt{paper} was replaced by \texttt{True.intro} while its
type was left unchanged.

To check both exports in a fresh Google Colab CPU runtime with Git, curl and
Zstandard, run the following command from the directory containing \path{main.tex}.
\begin{center}
\small\verb|python3 -B anc/verify.py --work /content/bdc-run --fetch --no-sandbox|
\end{center}
The last option records that this runtime does not permit the extra Linux namespace sandbox.
Omit it on a machine that supports that sandbox. The script checks source and executable
digests, builds the project, tests the interfaces and passes both exports to
\verb|lake check --paranoid|. The recorded checker reports are in \path{anc/results.json}.

Kernel checks establish derivability of formal statements. They cannot certify the translation
from prose to Lean, originality, the bibliography or every informal step.

For an independent finite test, run \verb|python3 -B anc/finite.py|. With standard Python alone
it checks mask and run identities such as~\eqref{eq:2.4} and~\eqref{eq:4.2} on every binary
word of length at most seven and bounds $a_1$ using rational arithmetic.

\phantomsection
\section*{Contributions, use of AI and review status}\label{sec:methodology}
\addcontentsline{toc}{section}{Contributions, use of AI and review status}

\textbf{Research direction and proof discovery.}
HONGREN CHEN directed the investigation and, as the work progressed, suggested theoretical
tools for the AI system to try. The author considers this guidance important to finding the proof.
Under that direction, \texttt{gpt-6.3-astra-persistent} developed the mathematical argument.
AI systems produced most of the manuscript text. The initial draft records the use of Codex.

\textbf{Formalization and revision.}
For the Lean formalization the author used \texttt{Claude-fable-5.2-xhigh}
together with \texttt{gpt-6.3-astra-persistent}. OpenAI Codex (GPT-6) completed and audited the
end-to-end proof, ran the kernel checks and prepared this revision. It examined the earlier
draft and proof reports, compared the related preprints, checked bibliographic records, repeated
numerical checks, expanded proof details and corrected the conditional independence argument
in Section~\ref{sec:3.1}. Earlier editing, reference searches and small-case computations were AI-assisted.
The project records do not specify a model version for each of those tasks.
The numerical checks illustrate the formulas and supply no premise to the proof.

\textbf{Review by the author.}
For every formalized proposition in this paper, HONGREN CHEN has personally checked the
correspondence between the natural-language statement and its formulation in Lean. This review
includes all three main theorems. The author has not yet read all the proofs in full and plans to
rewrite the paper personally after understanding them. The author is sharing this preprint so that others
working on the binary deletion channel can examine and use the results now. It has not been peer reviewed.
\clearpage
\normalsize
\phantomsection\label{sec:references}

\end{document}